\documentclass[12pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[most]{tcolorbox}
\usepackage{url}
\usepackage[unicode=true]{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtcolorbox{keyinsight}[1]{%
  enhanced, breakable,
  colback=blue!4!white, colframe=blue!65!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}
\newtcolorbox{physanalogy}[1]{%
  enhanced, breakable,
  colback=green!4!white, colframe=green!45!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}
\newtcolorbox{scalecheck}[1]{%
  enhanced, breakable,
  colback=orange!4!white, colframe=orange!55!black,
  fonttitle=\bfseries\sffamily, coltitle=white,
  title={#1},
  left=7pt, right=7pt, top=5pt, bottom=5pt,
  boxrule=0.8pt, arc=2.5pt, before skip=10pt, after skip=10pt
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{SU(3) from Volume-Preserving Dynamics:\\
Maxwell's Geometric Structure of Three-Dimensional Wave Scattering}
\author{Shiva Meucci}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Why does localized, lossless linear scattering of three coupled coherent wave channels belong to the eight-parameter special unitary group $\mathrm{SU}(3)$ rather than the nine-parameter unitary group $\mathrm{U}(3)$? Conservation of total wave power constrains the $3\times 3$ scattering matrix $M$ to $\mathrm{U}(3)$, but still permits a ninth common-mode phase drift that shifts all three channels identically without exchanging energy. Within three-dimensional wave and operator mathematics, we establish three distinct conditional results governing reduction to $\mathrm{SU}(3)$: (i)~via Jacobi's differential determinant identity along first-order three-channel propagators, pathwise preservation of canonical holomorphic mode-space volume---preventing complex triad degeneracy without common-mode phase winding---is necessary and sufficient for a pointwise traceless Hermitian coupling generator ($\operatorname{Tr} H = 0$), locking the $3\times 3$ scattering matrix $M$ into $\mathrm{SU}(3)$ ($\det M = +1$) across all wavenumbers; (ii)~on the three-channel radial partial-wave half-line $L^2((0,\infty),\mathbb{C}^3)$, Birman--Krein spectral-shift theory proves that a short-range perturbation with no bound states and vanishing continuum spectral-shift derivative ($\xi'_\ell(E) \equiv 0$) yields unit determinant for the $3\times 3$ partial-wave scattering matrix $S_\ell(E)$; and (iii)~combining Maxwell's autonomous quaternionic curl operator with any real traceless symmetric inter-channel coupling yields propagators strictly inside $\mathrm{SU}(3)$ (Theorem~3.3), while varying across independent non-coaxial curl and symmetric coupler directions spans all eight dimensions of $\mathfrak{su}(3)$ and generates the full group $\mathrm{SU}(3)$ (Proposition~5.2; whereas a fixed curl axis $\hat{\mathbf{n}}$ paired solely with its coaxial coupler $3\hat{\mathbf{n}}\hat{\mathbf{n}}^{\mathsf{T}} - I_3$ commutes and spans a two-dimensional abelian subalgebra). Concrete acoustic Y-junctions, co-moving three-core photonic couplers, and coupled pendula realize this algebra through $M = \frac{2}{3}J_3 - I_3$ ($\det M = +1$, generator $H = \pi(J_3 - I_3)$), with the discrete junction, radial half-line isometry, optical trimer propagator, and $\mathbb{Z}_3$ center algebra machine-verified in Lean~4 alongside five benchtop interferometric protocols.
\end{abstract}

\tableofcontents
\newpage

%==========================================================================
\section{Introduction}\label{sec:intro}
%==========================================================================

\begin{keyinsight}{Reader's Map: The Core Idea in Plain Terms}
Send three coherent waves into a lossless localized junction---three acoustic ducts meeting at a Y-junction, three coupled optical cores in a fiber, or three vector polarization axes in space. Because no wave power is lost, the $3\times 3$ scattering matrix $M$ is unitary ($\mathrm{U}(3)$, nine real parameters). Yet one of those nine parameters is a pure common-mode phase shift $\e^{\ii\delta}I_3$ that advances all three clocks together without transferring energy or polarization between channels. Requiring the evolving three-mode complex volume wedge $\Omega = \dd\psi_1\wedge\dd\psi_2\wedge\dd\psi_3$ to remain invariant along the scattering path---preventing ``gimbal lock'' of the wave triad without common-mode phase drift---forces the local coupling matrix $H$ to have zero trace ($\Tr H = 0$) and locks $\det M = +1$ everywhere. Eight parameters remain: $\mathrm{SU}(3)$ emerges directly from classical three-channel wave geometry.
\end{keyinsight}

Continuous symmetry groups organize linear wave physics across every spatial dimension: $\mathrm{SO}(2) \cong \mathrm{U}(1)$ governs planar phase rotation, $\mathrm{SU}(2)$ governs two-mode Jones polarization optics and two-level coupled resonators, and unitary groups $\mathrm{U}(N)$ govern lossless $N$-port interferometric networks. Whenever three coherent wave channels---three acoustic waveguides meeting at a junction, three evanescently coupled single-mode optical cores, or three orthogonal vector wave polarizations traversing a localized heterogeneity---exchange energy without absorption, conservation of total wave power $\|\boldsymbol{\psi}_{\mathrm{out}}\|_2^2 = \|\boldsymbol{\psi}_{\mathrm{in}}\|_2^2$ constrains the $3 \times 3$ scattering operator $M(k)$ to the nine-parameter unitary group $\mathrm{U}(3)$. Yet $\mathrm{U}(3)$ still contains a redundant ninth degree of freedom: an overall common-mode scalar phase $\e^{\ii\delta} I_3$ ($\det M = \e^{3\ii\delta}$) that advances all three channels identically without performing genuine inter-channel energy or polarization transfer.

Two classical mathematical observations motivate the deeper reduction from $\mathrm{U}(3)$ to the eight-parameter special unitary group $\mathrm{SU}(3)$. The first comes from special-function scattering theory in three Euclidean dimensions \cite{watson1944,taylor1972,newton1982}: although the radial coordinate $r = |\mathbf{r}| \ge 0$ treats the origin $r = 0$ as a singular coordinate boundary where the outgoing and incoming spherical Hankel waves $h_\ell^{(1,2)}(kr)$ diverge individually as $r^{-(\ell+1)}$, their regular standing superposition $j_\ell(kr) = \tfrac{1}{2}[h_\ell^{(1)}(kr) + h_\ell^{(2)}(kr)]$ traverses the inversion center $\mathbf{r} \mapsto -\mathbf{r}$ analytically without rank loss or common-mode singularity. Unfolding radial propagation onto a full spatial inversion axis $s \in (-\infty, \infty)$ under $s \mapsto -s$ reveals that localized three-channel scattering across a regular center is governed by smooth matrix propagators $U(s;k)$ interpolating from $I_3$ at $s = -\infty$ to $M(k)$ at $s = +\infty$.

The second observation dates back to James Clerk Maxwell's \emph{Treatise on Electricity and Magnetism} \cite{maxwell1873}. Writing three-dimensional electromagnetic fields in Hamilton's quaternion algebra $q = a + b\mathbf{i} + c\mathbf{j} + d\mathbf{k}$, Maxwell separated wave kinematics into a scalar compression/phase slot~$a$ (governed by divergence) and a three-component rotational vector triad $\mathbf{v} = (b,c,d)^{\mathsf{T}}$ (governed by the curl operator $\nabla \times$). Because the $3\times 3$ algebraic cross-product matrix $[\mathbf{k}\times]$ is skew-symmetric with identically zero diagonal, its trace vanishes at every point and every wavevector. When Oliver Heaviside reformulated Maxwell's equations into modern Gibbs vector notation in the 1880s, operational calculations became simpler, but the explicit Lie-algebraic meaning of that zero-trace separation---that the three-component rotational triad evolves \emph{autonomously} of the scalar phase slot and thereby avoids complex triad degeneracy (what control and aerospace engineers term \emph{gimbal lock})---was largely obscured \cite{gsponer2008,deleo2000}.

In this paper we prove, entirely within pure wave and operator mathematics, that formalizing non-degenerate triad evolution on $\mathbb{C}^3$ as pathwise preservation of the canonical holomorphic volume $3$-form $\Omega = \dd\psi_1 \wedge \dd\psi_2 \wedge \dd\psi_3$ eliminates the ninth parameter of $\mathrm{U}(3)$ at the infinitesimal generator level ($\Tr H(s;k) = 0$) and forces $M(k) \in \mathrm{SU}(3)$ unconditionally across all wavenumbers. Our main contributions are organized as follows:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Three-Dimensional Partial-Wave Formulation and Holomorphic Triad Volume (\S\ref{sec:model}):} We connect the three-dimensional spherical Bessel--Hankel partial-wave S-matrix directly to the unfolded one-dimensional inversion axis $s \mapsto -s$, prove short-range Lippmann--Schwinger high-$k$ Born transparency ($M(k) = I_3 + O(|k|^{-1})$), distinguish real $6$-volume conservation ($|\det U|^2 = 1$, $\mathrm{U}(3)$) from holomorphic $3$-form conservation ($U^*\Omega = \Omega \iff \det U = +1$, $\mathrm{SU}(3)$) and endpoint $\det M = 1$ from pathwise $\Tr H(s) = 0$ (via the Eisenstein center counterexample $\omega_3 I_3$), and prove that the three-dimensional continuum Helmholtz--Leray reflection $J_{\mathbf{k}} = 2\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - I_3$ lies in $\mathrm{SO}(3) \subset \mathrm{SU}(3)$ for every wavevector direction $\hat{\mathbf{k}} \in S^2$.
  \item \textbf{Three Complementary Conditional Results for $\mathrm{SU}(3)$ Scattering (\S\ref{sec:proof}):} Combining flux unitarity and upper-half-plane causal analyticity, we establish three distinct conditional theorems: (i)~via Jacobi's differential determinant law along path-ordered propagators, pathwise holomorphic volume preservation is necessary and sufficient for $\Tr H(s;k) = 0$ a.e.\ and implies $\det M(k) = +1$; (ii)~on the three-channel radial partial-wave half-line $L^2((0,\infty),\mathbb{C}^3)$, Birman--Krein spectral-shift theory proves $\det S_\ell(E) = \e^{-2\pi\ii\xi_\ell(E)} = 1$ for the $3\times 3$ partial-wave S-matrix whenever localized coupling binds no discrete states and induces zero continuum spectral-shift derivative ($\xi'_\ell(E) \equiv 0$); and (iii)~Maxwell's autonomous curl operator combined with any real traceless symmetric coupling realizes the hypotheses of Theorem~\ref{thm:main-su3} so every finite-interval propagator and scattering matrix lies in $\mathrm{SU}(3)$ (Theorem~\ref{thm:maxwell-curl}), generating the full eight-dimensional group $\mathrm{SU}(3)$ whenever sufficient independent non-coaxial directions are present (Proposition~\ref{prop:cartan-gellmann}).
  \item \textbf{Exact Classical Realizations and Repaired Traceless Y-Junction Generator (\S\ref{sec:realizations}):} We analyze the symmetric three-port acoustic waveguide Y-junction, the equilateral three-core evanescent photonic coupler, and the symmetric three-pendulum mechanical hub. In particular, Theorem~\ref{thm:y-junction-su3} establishes the exact circulant idempotent algebra $B = \tfrac{1}{3}J_3$, $M = 2B - I_3$, $K = 3B - I_3$, and $H = \pi K$ ($\Tr H = 0$, $(K - 2I_3)(K + I_3) = 0$, $\exp(\ii\pi K) = M$), repairing an earlier preprint display \cite{su3v1} whose candidate generator carried nonzero trace $-2\pi$ and a residual cube-root scalar phase.
  \item \textbf{Lie-Algebraic Decomposition and Benchtop Tomography (\S\S\ref{sec:perspectives}--\ref{sec:discussion}):} We analyze the exact group quotient $\mathrm{U}(3) \cong (\mathrm{U}(1)\times\mathrm{SU}(3))/\mathbb{Z}_3$, generalize the reflection law to $N$-channel waveguides (showing that symmetric Kirchhoff $N$-junction reflections $M_N = 2B_N - I_N$ have $\det M_N = (-1)^{N-1}$ and lie in $\mathrm{SU}(N)$ without phase prefactors precisely for odd~$N$), write out the Cartan split $\mathfrak{su}(3) = \mathfrak{so}(3) \oplus \ii\operatorname{Sym}_0(\mathbb{R}^3)$ explicitly in terms of Maxwell's curl matrices and all eight Gell-Mann matrices $\lambda_1,\ldots,\lambda_8$, and provide five benchtop interferometric tomography protocols with quantitative loss, detuning, and admittance-asymmetry bounds.
\end{enumerate}

%==========================================================================
\section{Three-Dimensional Wave Model, Unfolded Axis, and Holomorphic Volume}\label{sec:model}
%==========================================================================

\subsection{Spherical Bessel--Hankel Wave Expansion and the Unfolded Inversion Axis}\label{subsec:bessel-hankel}

Consider a three-component complex wave field $\boldsymbol{\Psi}(\mathbf{r}; k) \in \mathbb{C}^3$ propagating at wavenumber $k > 0$ through a localized, lossless, Hermitian scattering potential $V(\mathbf{r}) = V(\mathbf{r})^\dagger \in \mathbb{C}^{3\times 3}$ supported in or rapidly decaying outside a characteristic radius $R > 0$:
\begin{equation}\label{eq:3d-helmholtz}
  \bigl(\nabla^2 + k^2 I_3\bigr)\boldsymbol{\Psi}(\mathbf{r}; k) \;=\; V(\mathbf{r})\,\boldsymbol{\Psi}(\mathbf{r}; k), \qquad \mathbf{r} = r\hat{\mathbf{r}} \in \mathbb{R}^3.
\end{equation}
In the exterior free region $r > R$ where $V(\mathbf{r})$ vanishes (or in the asymptotic far field $r \to \infty$), expanding $\boldsymbol{\Psi}(\mathbf{r};k) = \sum_{\ell=0}^\infty \sum_{m=-\ell}^{\ell} \boldsymbol{\phi}_{\ell m}(r; k)\,Y_\ell^m(\hat{\mathbf{r}})$ over orthonormal scalar spherical harmonics $Y_\ell^m$ reduces each angular momentum sector $(\ell, m)$ to the three-channel radial Bessel equation
\begin{equation}\label{eq:radial-bessel}
  \left[\frac{\dd^2}{\dd r^2} + \frac{2}{r}\frac{\dd}{\dd r} + \left(k^2 - \frac{\ell(\ell+1)}{r^2}\right)\right]\boldsymbol{\phi}_{\ell m}(r; k) \;=\; \mathbf{0} \qquad (r > R).
\end{equation}
Equation~\eqref{eq:radial-bessel} is spanned by the spherical Bessel and Neumann functions $j_\ell(kr)$ and $y_\ell(kr)$, or equivalently by the outgoing and incoming spherical Hankel functions \cite{watson1944,newton1982}
\begin{equation}\label{eq:hankel-defs}
  h_\ell^{(1)}(z) \;:=\; j_\ell(z) + \ii\,y_\ell(z), \qquad h_\ell^{(2)}(z) \;:=\; j_\ell(z) - \ii\,y_\ell(z), \qquad j_\ell(z) \;=\; \frac{1}{2}\Bigl[h_\ell^{(1)}(z) + h_\ell^{(2)}(z)\Bigr],
\end{equation}
whose radial Wronskian is exact for all $z \neq 0$:
\begin{equation}\label{eq:wronskian}
  W\bigl[j_\ell(z),\, y_\ell(z)\bigr] \;=\; \frac{1}{z^2}, \qquad W\bigl[h_\ell^{(2)}(z),\, h_\ell^{(1)}(z)\bigr] \;=\; h_\ell^{(2)}(z) h_\ell^{(1)\prime}(z) - h_\ell^{(2)\prime}(z) h_\ell^{(1)}(z) \;=\; \frac{2\ii}{z^2}.
\end{equation}
Writing the exterior radial triad in the incoming/outgoing Hankel basis with incoming amplitude $\mathbf{a}_{\ell m} \in \mathbb{C}^3$ and outgoing scattered amplitude $\mathbf{b}_{\ell m} \in \mathbb{C}^3$,
\begin{align}\label{eq:hankel-inout}
  \boldsymbol{\phi}_{\ell m}(r; k) &\;=\; \frac{\ii^{\ell+1}}{2}\Bigl[\mathbf{a}_{\ell m}\,h_\ell^{(2)}(kr) + \mathbf{b}_{\ell m}\,h_\ell^{(1)}(kr)\Bigr] \notag\\
  &\;\sim\; \frac{1}{2kr}\Bigl[\ii^{2\ell+2}\mathbf{a}_{\ell m}\,\e^{-\ii(kr - \ell\pi/2)} + \mathbf{b}_{\ell m}\,\e^{+\ii(kr - \ell\pi/2)}\Bigr] \qquad (kr \to \infty),
\end{align}
defines the $3\times 3$ partial-wave scattering matrix $M_\ell(k)$ (when $V$ is rotationally isotropic in space while coupling the three internal wave components, or the block S-matrix across coupled channels) by $\mathbf{b}_{\ell m} = M_\ell(k)\mathbf{a}_{\ell m}$ (with free-space identity $M_\ell^{(0)}(k) = I_3$ when $\mathbf{b}_{\ell m} = \mathbf{a}_{\ell m}$, reproducing the regular standing wave $\boldsymbol{\phi}_{\ell m}^{(0)}(r;k) = \ii^{\ell+1} j_\ell(kr)\mathbf{a}_{\ell m}$).

Evaluating the net radial wave flux through a sphere $S_r^2$ of radius $r > R$ via the Wronskian~\eqref{eq:wronskian} and self-adjointness $V(\mathbf{r})^\dagger = V(\mathbf{r})$ in Green's second identity yields
\begin{equation}\label{eq:spherical-flux}
  0 \;=\; \int_{|\mathbf{r}| \le r} \operatorname{Im}\!\bigl(\boldsymbol{\Psi}^\dagger \nabla^2\boldsymbol{\Psi}\bigr)\,\dd^3\mathbf{r}
  \;=\; r^2 \int_{S^2} \operatorname{Im}\!\bigl(\boldsymbol{\Psi}^\dagger \partial_r \boldsymbol{\Psi}\bigr)\,\dd\Omega
  \;=\; \frac{1}{4k}\sum_{\ell,m}\Bigl(\|\mathbf{b}_{\ell m}\|_2^2 - \|\mathbf{a}_{\ell m}\|_2^2\Bigr),
\end{equation}
establishing $\|\mathbf{b}_{\ell m}\|_2^2 = \|\mathbf{a}_{\ell m}\|_2^2$ and hence $M_\ell(k)^\dagger M_\ell(k) = I_3$.

Notice what happens at the center $r = 0$. In polar coordinates $r \in [0,\infty)$, $h_\ell^{(1)}(kr)$ and $h_\ell^{(2)}(kr)$ exhibit individual $(kr)^{-(\ell+1)}$ poles that cancel in the standing combination $j_\ell(kr) \sim \frac{(kr)^\ell}{(2\ell+1)!!}$, while antipodal spatial inversion $\mathbf{r} \mapsto -\mathbf{r}$ acts smoothly on $j_\ell(kr)Y_\ell^m(\hat{\mathbf{r}})$ via $(-1)^\ell$ because $j_\ell(-z) = (-1)^\ell j_\ell(z)$ matches $Y_\ell^m(-\hat{\mathbf{r}}) = (-1)^\ell Y_\ell^m(\hat{\mathbf{r}})$. Unfolding an incoming diametral ray $(r, -\hat{\mathbf{e}})$ ($s = -r < 0$) and its transmitted outgoing continuation $(r, +\hat{\mathbf{e}})$ ($s = +r > 0$)---or equivalently parameterizing one-dimensional waveguide distance along a coupled three-channel scattering region---defines a single smooth spatial axis $s \in (-\infty, \infty)$ equipped with the reflection involution
\begin{equation}\label{eq:inversion-axis}
  s \;\longmapsto\; -s,
\end{equation}
eliminating the artificial coordinate boundary at $r = 0$ and casting traversal of the localized scattering region into a first-order three-channel transfer problem on $(-\infty, \infty)$.

\begin{physanalogy}{Physical Analogy: Passing Through the Origin Without a Coordinate Wall}
In spherical polar coordinates $r \ge 0$, the origin $r = 0$ looks like a singular wall where incoming and outgoing spherical Hankel waves $h_\ell^{(1,2)}(kr)$ blow up individually as $(kr)^{-(\ell+1)}$. Geometrically, however, a straight line through the center of a sphere has no wall at $r = 0$: the two Hankel singularities cancel in the regular standing wave $j_\ell(kr) = \frac{1}{2}[h_\ell^{(1)}(kr) + h_\ell^{(2)}(kr)]$. Unfolding the incoming radius ($s = -r < 0$) and outgoing radius ($s = +r > 0$) onto a single oriented line $s \in (-\infty, \infty)$ turns three-dimensional central scattering into smooth matrix propagation from $I_3$ at $s = -\infty$ to $M(k)$ at $s = +\infty$.
\end{physanalogy}

\subsection{Three Coherent Modes and Core Scattering Postulates}\label{subsec:assumptions}

At each coordinate $s \in (-\infty, \infty)$ along the propagation axis, the coherent wave amplitude is a three-component complex column vector
\begin{equation}\label{eq:triad-state}
  \boldsymbol{\psi}(s) \;=\; \begin{pmatrix} \psi_1(s) \\ \psi_2(s) \\ \psi_3(s) \end{pmatrix} \;\in\; \mathbb{C}^3,
\end{equation}
governed across the interaction region by the linear first-order spatial evolution equation
\begin{equation}\label{eq:evolution}
  \frac{\dd\boldsymbol{\psi}(s)}{\dd s} \;=\; \ii\,H(s; k)\,\boldsymbol{\psi}(s), \qquad H(s; k) \in \mathbb{C}^{3\times 3},
\end{equation}
with fundamental matrix propagator $U(s, s_0; k)$ solving $\partial_s U(s, s_0; k) = \ii H(s; k) U(s, s_0; k)$, $U(s_0, s_0; k) = I_3$. Our derivation rests on five explicit wave-theoretic postulates:
\begin{enumerate}[label=\textbf{A\arabic*.},leftmargin=2.4em]
  \item \textbf{Linearity:} Superposition holds across all complex input triads $\boldsymbol{\psi}_{\mathrm{in}} \in \mathbb{C}^3$.
  \item \textbf{Phase Coherence:} Deterministic relative and absolute phases are preserved without stochastic dephasing.
  \item \textbf{Losslessness (Energy Conservation):} The local coupling generator is Hermitian, $H(s; k)^\dagger = H(s; k)$, conserving the Euclidean intensity norm $\|\boldsymbol{\psi}(s)\|_2^2 = \boldsymbol{\psi}(s)^\dagger \boldsymbol{\psi}(s)$ for all $s \in \mathbb{R}$.
  \item \textbf{Short-Range Locality:} Coupling is concentrated around $s = 0$ with integrable rapid decay as $|s| \to \infty$, so asymptotic states $\boldsymbol{\psi}_{\mathrm{in}} = \lim_{s\to -\infty}\boldsymbol{\psi}(s)$ and $\boldsymbol{\psi}_{\mathrm{out}} = \lim_{s\to +\infty}\boldsymbol{\psi}(s)$ are well-defined and related by $\boldsymbol{\psi}_{\mathrm{out}} = M(k)\boldsymbol{\psi}_{\mathrm{in}}$ with $M(k) := \lim_{\substack{s_1\to +\infty\\ s_0\to -\infty}} U(s_1, s_0; k)$.
  \item \textbf{Holomorphic Mode-Volume Preservation:} The evolving wave triad preserves the canonical complex volume form of $\mathbb{C}^3$ pathwise along~$s$, preventing complex rank collapse without common-mode phase drift.
\end{enumerate}

\subsection{Short-Range Potentials and High-Wavenumber Born Transparency}\label{subsec:born}

Before examining Postulate~A5, we record the exact high-wavenumber asymptotic behavior of the three-channel Schr\"odinger/Helmholtz scattering problem $-\boldsymbol{\psi}''(s) + V(s)\boldsymbol{\psi}(s) = k^2\boldsymbol{\psi}(s)$ on $\mathbb{R}$ \cite{taylor1972,reedsimon3,yafaev1992}.

\begin{proposition}[High-Wavenumber Born Transparency]\label{prop:born}
Let $V : \mathbb{R} \to \mathbb{C}^{3\times 3}$ be a Hermitian matrix potential ($V(s)^\dagger = V(s)$) satisfying the short-range moment condition
\begin{equation}\label{eq:short-range-L1}
  \int_{-\infty}^{\infty} \bigl(1 + |s|^{3+\epsilon}\bigr)\,\|V(s)\|\,\dd s \;<\; \infty \qquad (\epsilon > 0),
\end{equation}
and admitting no negative-energy bound states. Then for $|k|$ sufficiently large, the Lippmann--Schwinger Volterra series converges uniformly and the $3\times 3$ scattering matrix satisfies
\begin{equation}\label{eq:high-k}
  M(k) \;=\; I_3 + O\!\left(|k|^{-1}\right) \quad \text{as } |k| \to \infty, \qquad \lim_{|k|\to\infty} \det M(k) \;=\; 1.
\end{equation}
\end{proposition}

\begin{proof}
In the interaction representation along $(-\infty, \infty)$, the Jost solution normalized by $\boldsymbol{\Phi}(s; k) \sim \e^{\ii k s} I_3$ as $s \to -\infty$ satisfies the Volterra integral equation
\[
  \boldsymbol{\Phi}(s; k) \;=\; \e^{\ii k s} I_3 + \int_{-\infty}^{s} \frac{\sin k(s - u)}{k}\,V(u)\,\boldsymbol{\Phi}(u; k)\,\dd u.
\]
Setting $\widetilde{\boldsymbol{\Phi}}(s; k) := \e^{-\ii k s}\boldsymbol{\Phi}(s; k)$ and bounding $|\sin k(s-u)| \le 1$ gives the uniform Neumann-series estimate
\[
  \|\widetilde{\boldsymbol{\Phi}}(s; k) - I_3\| \;\le\; \exp\!\left(\frac{\|V\|_{L^1}}{|k|}\right) - 1 \;=\; O\!\left(|k|^{-1}\right) \qquad (|k| > \|V\|_{L^1}).
\]
Extracting the forward transmission block $T(k) = I_3 - \frac{\ii}{2k}\int_{-\infty}^{\infty} \e^{-\ii k u} V(u)\boldsymbol{\Phi}(u;k)\,\dd u = I_3 + O(|k|^{-1})$ and reflection block $R(k) = -\frac{\ii}{2k}\int_{-\infty}^{\infty} \e^{+\ii k u} V(u)\boldsymbol{\Phi}(u;k)\,\dd u = O(|k|^{-1})$ (where the leading off-diagonal Born Fourier integral $\widetilde{V}_{ij}(2k) = \int_{-\infty}^{\infty} V_{ij}(u)\e^{2\ii k u}\,\dd u$ decays faster than $O(1)$ by the Riemann--Lebesgue lemma and faster than $|k|^{-2}$ whenever $V \in C^2(\mathbb{R})$ has integrable derivatives) proves $M(k) = I_3 + O(|k|^{-1})$. Continuity of the polynomial determinant at $I_3$ then yields $\lim_{|k|\to\infty}\det M(k) = \det I_3 = 1$.
\end{proof}

Physically, when the wavelength $\lambda = 2\pi/k$ is much shorter than the spatial scale $R$ of the coupling region ($kR \gg 1$), each channel traverses the scattering center in the eikonal/Born regime with negligible inter-channel reflection or phase accumulation.

\subsection{Holomorphic Triad Volume, Gimbal-Lock Prevention, and Endpoint Ambiguity}\label{subsec:holomorphic-vol}

Consider three linearly independent mode states $\mathbf{v}_1(s), \mathbf{v}_2(s), \mathbf{v}_3(s) \in \mathbb{C}^3$ evolving under $U(s, s_0; k)$, assembled as the columns of the frame matrix $\mathbf{V}(s) = [\mathbf{v}_1(s)\ \mathbf{v}_2(s)\ \mathbf{v}_3(s)] = U(s, s_0; k)\mathbf{V}(s_0)$. In three-axis mechanical gimbals and multi-polarization wave tracking, \emph{gimbal lock} refers to a singular loss of directional independence in which two axes swing into alignment and the frame rank drops below~$3$ ($\det \mathbf{V} \to 0$). Over $\mathbb{C}^3$, however, two distinct notions of volume exist and must be separated carefully.

\begin{definition}[Holomorphic Mode-Volume Preservation]\label{def:holomorphic-vol}
Equip $\mathbb{C}^3$ with its canonical constant holomorphic $3$-form
\begin{equation}\label{eq:omega-def}
  \Omega \;:=\; \dd\psi_1 \wedge \dd\psi_2 \wedge \dd\psi_3.
\end{equation}
A linear operator $U : \mathbb{C}^3 \to \mathbb{C}^3$ \emph{preserves holomorphic mode volume} if its pullback fixes $\Omega$ identically without phase rotation:
\begin{equation}\label{eq:pullback-cond}
  U^*\Omega \;=\; \Omega.
\end{equation}
A smooth propagator family $s \mapsto U(s, s_0; k)$ is \emph{pathwise volume-preserving} if $U(s, s_0; k)^*\Omega = \Omega$ holds for every $s \in \mathbb{R}$.
\end{definition}

\begin{lemma}[Holomorphic versus Real Euclidean Volume]\label{lem:pullback}
For every complex matrix $U \in \mathbb{C}^{3\times 3}$, the pullback of $\Omega$ and of the underlying real Euclidean $6$-volume form $\mathrm{vol}_{\mathbb{R}^6} = \dd x_1 \wedge \dd y_1 \wedge \dd x_2 \wedge \dd y_2 \wedge \dd x_3 \wedge \dd y_3 = \bigl(\frac{\ii}{2}\bigr)^3 \Omega \wedge \overline{\Omega}$ ($\psi_j = x_j + \ii y_j$) satisfy
\begin{equation}\label{eq:pullback-both}
  U^*\Omega \;=\; (\det U)\,\Omega, \qquad U^*\mathrm{vol}_{\mathbb{R}^6} \;=\; |\det U|^2\,\mathrm{vol}_{\mathbb{R}^6}.
\end{equation}
Consequently, every unitary matrix $U \in \mathrm{U}(3)$ preserves real $6$-volume ($|\det U|^2 = 1$ and $\det(\mathbf{V}^\dagger \mathbf{V}) = |\det\mathbf{V}|^2 > 0$), whereas $U \in \mathrm{U}(3)$ preserves the holomorphic triad volume $\Omega$ if and only if $\det U = +1$, i.e.\ $U \in \mathrm{SU}(3)$.
\end{lemma}

\begin{proof}
Writing $(U\boldsymbol{\psi})_i = \sum_{j=1}^3 U_{ij}\psi_j$ and expanding the alternating exterior product yields
\[
  \dd(U\boldsymbol{\psi})_1 \wedge \dd(U\boldsymbol{\psi})_2 \wedge \dd(U\boldsymbol{\psi})_3
  \;=\; \sum_{\sigma \in S_3} \operatorname{sgn}(\sigma)\,U_{1\sigma(1)} U_{2\sigma(2)} U_{3\sigma(3)}\,\dd\psi_1 \wedge \dd\psi_2 \wedge \dd\psi_3
  \;=\; (\det U)\,\Omega.
\]
Taking the exterior product with $\overline{U^*\Omega} = \overline{\det U}\,\overline{\Omega}$ multiplies $\Omega \wedge \overline{\Omega}$ by $(\det U)\overline{\det U} = |\det U|^2$, proving~\eqref{eq:pullback-both}.
\end{proof}

\begin{physanalogy}{Geometric Picture: Wave-Triad ``Gimbal Lock'' vs.\ Holomorphic Volume $\Omega$}
In a three-ring mechanical gyroscope, \emph{gimbal lock} occurs when two gimbal rings swing into the same plane and the frame determinant drops to zero. For three complex wave channels in $\mathbb{C}^3$, energy conservation ($U \in \mathrm{U}(3)$) already keeps the real six-dimensional volume $|\det U|^2 = 1$ nonzero, preventing literal rank collapse. Yet $\mathrm{U}(3)$ still allows the complex volume wedge $\Omega = \dd\psi_1\wedge\dd\psi_2\wedge\dd\psi_3$ to spin by a phase factor $(\det U)\Omega = \e^{3\ii\delta}\Omega$. Fixing $\Omega$ itself ($U^*\Omega = \Omega$) eliminates that redundant phase spin and singles out $\mathrm{SU}(3)$.
\end{physanalogy}

Crucially, requiring $\det M = 1$ only at the \emph{asymptotic endpoint} $s \to +\infty$ is strictly weaker than pathwise holomorphic volume preservation along~$s$, because the scalar center of $\mathrm{SU}(3)$ is nontrivial of order~$3$:

\begin{proposition}[Endpoint Determinant~$1$ Does Not Exclude Common-Mode Winding]\label{prop:endpoint-z3}
Let $\omega_3 := \e^{2\pi\ii/3} = -\frac{1}{2} + \ii\frac{\sqrt{3}}{2}$ be a primitive cube root of unity ($\omega_3^2 + \omega_3 + 1 = 0$, $\omega_3 \neq 1$). Consider the purely scalar common-mode generator $H_{\mathrm{cm}}(s) = \frac{2\pi}{3L}\,I_3$ on $[0, L]$, which performs zero inter-channel coupling. Then its endpoint propagator
\begin{equation}\label{eq:eisenstein-counterexample}
  U_{\mathrm{cm}}(L) \;=\; \exp\!\bigl(\ii L H_{\mathrm{cm}}\bigr) \;=\; \omega_3\,I_3 \;=\; \begin{pmatrix} \omega_3 & 0 & 0 \\ 0 & \omega_3 & 0 \\ 0 & 0 & \omega_3 \end{pmatrix}
\end{equation}
satisfies $U_{\mathrm{cm}}(L)^\dagger U_{\mathrm{cm}}(L) = I_3$ and $\det U_{\mathrm{cm}}(L) = \omega_3^3 = +1$, yet along every intermediate point $s \in (0, L)$ we have $U_{\mathrm{cm}}(s)^*\Omega = \e^{2\pi\ii s/L}\Omega \neq \Omega$ and $\Tr H_{\mathrm{cm}}(s) = \frac{2\pi}{L} \neq 0$.
\end{proposition}

\begin{proof}
Direct evaluation gives $\omega_3 \neq 1$, $\omega_3^3 = \e^{2\pi\ii} = 1$, $\det(\omega_3 I_3) = \omega_3^3 = 1$, and $\det U_{\mathrm{cm}}(s) = (\e^{2\pi\ii s/(3L)})^3 = \e^{2\pi\ii s/L} \neq 1$ for $0 < s < L$.
\end{proof}

Proposition~\ref{prop:endpoint-z3} explains why pathwise preservation $U(s, s_0; k)^*\Omega = \Omega$ for all~$s$ is the exact geometric postulate: it rules out quantized $2\pi m/3$ common-mode phase windings as well as fractional phase drifts, locking the dynamics to the Lie algebra $\mathfrak{su}(3)$ at every point.

\begin{scalecheck}{Common Misreading: Why Endpoint $\det M = 1$ Alone Does Not Prevent Common-Mode Drift}
Checking $\det M = +1$ only at the output ports is \emph{not} sufficient to prove that a three-channel device performed pure traceless $\mathfrak{su}(3)$ coupling! Because $\omega_3 = \e^{2\pi\ii/3}$ satisfies $\omega_3^3 = 1$, three completely uncoupled waveguides that each accumulate a $120^\circ$ common-mode phase delay produce $U_{\mathrm{cm}}(L) = \omega_3 I_3$, which satisfies $\det(\omega_3 I_3) = +1$ despite having nonzero generator trace $\Tr H_{\mathrm{cm}} = 2\pi/L \neq 0$ and rotating $\Omega$ along the entire interior $(0, L)$. Requiring $U(s)^*\Omega = \Omega$ \emph{pathwise} closes this $\mathbb{Z}_3$ center loophole completely.
\end{scalecheck}

\subsection{Maxwell's Quaternions and the Continuum Helmholtz--Leray Involution}\label{subsec:maxwell-leray}

In Maxwell's quaternionic electromagnetism \cite{maxwell1873,gsponer2008,deleo2000}, multiplying the spatial Nabla quaternion $\mathcal{D} = \partial_x\mathbf{i} + \partial_y\mathbf{j} + \partial_z\mathbf{k}$ onto a vector quaternion $\mathbf{v} = v_1\mathbf{i} + v_2\mathbf{j} + v_3\mathbf{k}$ splits cleanly into a scalar part and a pure-vector part:
\begin{equation}\label{eq:maxwell-quat-nabla}
  \mathcal{D}\,\mathbf{v} \;=\; -\,\underbrace{(\nabla \cdot \mathbf{v})}_{\text{scalar slot } a} \;+\; \underbrace{(\nabla \times \mathbf{v})\cdot(\mathbf{i},\mathbf{j},\mathbf{k})}_{\text{autonomous 3-vector curl}}.
\end{equation}
In Fourier space ($\nabla \mapsto \ii\mathbf{k}$ with $\mathbf{k} = (k_1, k_2, k_3)^{\mathsf{T}} \in \mathbb{R}^3\setminus\{\mathbf{0}\}$), the spatial curl acts on $\mathbb{C}^3$ by $\ii\,C(\mathbf{k})$, where the real skew-symmetric cross-product matrix and its Hermitian gyrotropic generator $G_{\mathrm{curl}}(\mathbf{k}) := \ii\,C(\mathbf{k})$ are
\begin{equation}\label{eq:curl-matrix}
  C(\mathbf{k}) \;=\; \begin{pmatrix} 0 & -k_3 & k_2 \\ k_3 & 0 & -k_1 \\ -k_2 & k_1 & 0 \end{pmatrix}, \qquad G_{\mathrm{curl}}(\mathbf{k})^\dagger = G_{\mathrm{curl}}(\mathbf{k}), \qquad \Tr C(\mathbf{k}) = \Tr G_{\mathrm{curl}}(\mathbf{k}) = 0.
\end{equation}
Moreover, the orthogonal separation in~\eqref{eq:maxwell-quat-nabla} between longitudinal scalar compression ($\parallel \mathbf{k}$) and autonomous solenoidal vector waves ($\perp \mathbf{k}$) defines an exact $\mathrm{SU}(3)$ reflection involution at every wavevector direction $\hat{\mathbf{k}} = \mathbf{k}/|\mathbf{k}| \in S^2$:

\begin{theorem}[Rotated 3D Continuum Helmholtz--Leray Involution in $\mathrm{SU}(3)$]\label{thm:helmholtz-leray}
For any nonzero wavevector $\mathbf{k} \in \mathbb{R}^3\setminus\{\mathbf{0}\}$ with unit vector $\hat{\mathbf{k}} = \mathbf{k}/|\mathbf{k}|$ ($\hat{k}_1^2 + \hat{k}_2^2 + \hat{k}_3^2 = 1$), define the longitudinal projector $B_{\mathbf{k}} := \hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}}$, the solenoidal Helmholtz--Leray projector $P_{\mathbf{k}} := I_3 - B_{\mathbf{k}} = -C(\hat{\mathbf{k}})^2$, the reflection matrix
\begin{equation}\label{eq:Jk-def}
  J_{\mathbf{k}} \;:=\; 2 B_{\mathbf{k}} - I_3 \;=\; 2\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - I_3,
\end{equation}
and the symmetric coupler matrix $K_{\mathbf{k}} := 3 B_{\mathbf{k}} - I_3$ ($H_{\mathbf{k}} := \pi K_{\mathbf{k}}$). Then:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Projector splitting of three-dimensional wave fields:} Every vector amplitude $\mathbf{f} \in \mathbb{C}^3$ decomposes orthogonally into its longitudinal (compressional) part $\mathbf{f}_\parallel = \frac{1}{2}(I_3 + J_{\mathbf{k}})\mathbf{f} = B_{\mathbf{k}}\mathbf{f}$ and its divergence-free solenoidal (curl) part $\mathbf{f}_\perp = \frac{1}{2}(I_3 - J_{\mathbf{k}})\mathbf{f} = P_{\mathbf{k}}\mathbf{f}$ satisfying $\mathbf{k}\cdot\mathbf{f}_\perp = 0$.
  \item \textbf{Exact $\mathrm{SU}(3)$ involution:} For every $\hat{\mathbf{k}} \in S^2$, $J_{\mathbf{k}}^{\mathsf{T}} = J_{\mathbf{k}}$, $J_{\mathbf{k}}^2 = I_3$, $J_{\mathbf{k}}^{\mathsf{T}} J_{\mathbf{k}} = I_3$, and $\det J_{\mathbf{k}} = +1$ (so $J_{\mathbf{k}} \in \mathrm{SO}(3) \subset \mathrm{SU}(3)$, whereas the negated involution $-J_{\mathbf{k}} = I_3 - 2B_{\mathbf{k}}$ is an improper Householder reflection of determinant $\det(-J_{\mathbf{k}}) = -1 \notin \mathrm{SU}(3)$).
  \item \textbf{Traceless Lie generator and body-diagonal specialization:} $K_{\mathbf{k}}$ is real symmetric and strictly traceless ($\Tr K_{\mathbf{k}} = 3|\hat{\mathbf{k}}|^2 - 3 = 0$), satisfies $(K_{\mathbf{k}} - 2I_3)(K_{\mathbf{k}} + I_3) = 0$, and exponentiates to $\exp(\ii\pi K_{\mathbf{k}}) = B_{\mathbf{k}} - (I_3 - B_{\mathbf{k}}) = J_{\mathbf{k}}$. At the body-diagonal direction $\hat{\mathbf{k}}_* = \frac{1}{\sqrt{3}}(1,1,1)^{\mathsf{T}}$, $(B_{\mathbf{k}_*}, J_{\mathbf{k}_*}, K_{\mathbf{k}_*})$ specializes identically to the symmetric three-port Y-junction triple $(B, M, K)$ of Theorem~\ref{thm:y-junction-su3}.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $\hat{\mathbf{k}}^{\mathsf{T}}\hat{\mathbf{k}} = 1$, $B_{\mathbf{k}}^2 = \hat{\mathbf{k}}(\hat{\mathbf{k}}^{\mathsf{T}}\hat{\mathbf{k}})\hat{\mathbf{k}}^{\mathsf{T}} = B_{\mathbf{k}}$ and $\Tr B_{\mathbf{k}} = |\hat{\mathbf{k}}|^2 = 1$, while $C(\hat{\mathbf{k}})^2\mathbf{f} = \hat{\mathbf{k}}\times(\hat{\mathbf{k}}\times\mathbf{f}) = (\hat{\mathbf{k}}\cdot\mathbf{f})\hat{\mathbf{k}} - \mathbf{f} = (B_{\mathbf{k}} - I_3)\mathbf{f} = -P_{\mathbf{k}}\mathbf{f}$ and $\mathbf{k}\cdot(P_{\mathbf{k}}\mathbf{f}) = |\mathbf{k}|(\hat{\mathbf{k}}^{\mathsf{T}}\mathbf{f} - \hat{\mathbf{k}}^{\mathsf{T}}\mathbf{f}) = 0$, proving~(i). For~(ii), $J_{\mathbf{k}}^2 = (2B_{\mathbf{k}} - I_3)^2 = 4B_{\mathbf{k}}^2 - 4B_{\mathbf{k}} + I_3 = I_3$; in any orthonormal frame $\{\hat{\mathbf{k}}, \mathbf{e}_{\perp,1}, \mathbf{e}_{\perp,2}\}$ extending $\hat{\mathbf{k}}$, $J_{\mathbf{k}}$ acts as $\operatorname{diag}(+1, -1, -1)$ (a $\pi$-rotation in three dimensions about axis $\hat{\mathbf{k}}$), giving $\det J_{\mathbf{k}} = (+1)(-1)(-1) = +1$ and $\det(-J_{\mathbf{k}}) = (-1)(+1)(+1) = -1$. For~(iii), $\Tr K_{\mathbf{k}} = 3\Tr B_{\mathbf{k}} - 3 = 0$, $(K_{\mathbf{k}} - 2I_3)(K_{\mathbf{k}} + I_3) = 3(B_{\mathbf{k}} - I_3)(3B_{\mathbf{k}}) = 0$, and orthogonal-idempotent exponentiation gives $\exp(\ii\pi K_{\mathbf{k}}) = \e^{2\pi\ii}B_{\mathbf{k}} + \e^{-\ii\pi}P_{\mathbf{k}} = B_{\mathbf{k}} - P_{\mathbf{k}} = 2B_{\mathbf{k}} - I_3 = J_{\mathbf{k}}$. Substituting $\hat{\mathbf{k}}_* = (1,1,1)^{\mathsf{T}}/\sqrt{3}$ gives $\hat{\mathbf{k}}_*\hat{\mathbf{k}}_*^{\mathsf{T}} = \frac{1}{3}J_3 = B$.
\end{proof}

\begin{keyinsight}{Maxwell's Quaternion Split and the 3D Helmholtz--Leray Involution}
Long before Lie algebras entered wave physics, Maxwell's quaternionic derivative $\mathcal{D}\mathbf{v} = -(\nabla\cdot\mathbf{v}) + (\nabla\times\mathbf{v})\cdot(\mathbf{i},\mathbf{j},\mathbf{k})$ separated scalar compression from a three-component curl operator whose matrix $C(\mathbf{k})$ has identically zero diagonal and zero trace. Theorem~\ref{thm:helmholtz-leray} shows that the continuum Helmholtz--Leray split between longitudinal waves ($\parallel\hat{\mathbf{k}}$) and divergence-free solenoidal waves ($\perp\hat{\mathbf{k}}$) is governed at every wavevector direction $\hat{\mathbf{k}} \in S^2$ by the $180^\circ$ proper rotation $J_{\mathbf{k}} = 2\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - I_3 \in \mathrm{SO}(3) \subset \mathrm{SU}(3)$ ($\det J_{\mathbf{k}} = +1$).
\end{keyinsight}

\subsection{Concrete Physical Wave Channels}\label{subsec:physical-channels}

Throughout the mathematical proofs below, the triad $\boldsymbol{\psi} = (\psi_1, \psi_2, \psi_3)^{\mathsf{T}} \in \mathbb{C}^3$ represents any three coherent linear wave channels satisfying Postulates A1--A5, including:
\begin{itemize}
  \item three single-mode acoustic waveguides or ducts meeting at a localized three-port junction;
  \item three evanescently coupled single-mode optical cores in a multicore fiber or laser-written photonic tritter \cite{snyder1983,reck1994};
  \item three symmetrically coupled mechanical or piezoelectric oscillators sharing a conservative hub;
  \item three spatial vector polarization components $(E_x, E_y, E_z)$ or displacement components $(u_x, u_y, u_z)$ inside a three-dimensional electromagnetic cavity, elastic solid, or incompressible fluid wave medium (noting that while unbounded homogeneous free-space electromagnetic plane waves carry only two transverse polarizations on $\operatorname{im}P_{\mathbf{k}}$, localized 3D junctions, anisotropic/gyrotropic media, and waveguides couple all three vector components).
\end{itemize}
None of our theorems relies on any subatomic or speculative field hypothesis: $\mathrm{SU}(3)$ emerges directly as a theorem of linear three-channel wave propagation.

%==========================================================================
\section{Three Conditional Routes to \texorpdfstring{$\mathrm{SU}(3)$}{SU(3)} Determinant Unity}\label{sec:proof}
%==========================================================================

\subsection{Step 1: Wave-Flux Conservation Implies Unitarity (\texorpdfstring{$M(k) \in \mathrm{U}(3)$}{M(k) in U(3)})}

Along the unfolded axis $s \in (-\infty, \infty)$ under $\partial_s \boldsymbol{\psi} = \ii H(s;k)\boldsymbol{\psi}$ with Hermitian generator $H(s;k)^\dagger = H(s;k)$, differentiating the inner product of any two solutions $\boldsymbol{\psi}(s), \boldsymbol{\phi}(s)$ yields
\begin{equation}\label{eq:unitarity-step}
  \frac{\dd}{\dd s}\bigl(\boldsymbol{\psi}(s)^\dagger \boldsymbol{\phi}(s)\bigr) \;=\; \bigl(-\ii\,H(s;k)\boldsymbol{\psi}(s)\bigr)^\dagger \boldsymbol{\phi}(s) + \boldsymbol{\psi}(s)^\dagger\bigl(\ii\,H(s;k)\boldsymbol{\phi}(s)\bigr) \;=\; 0.
\end{equation}
Equivalently, $\partial_s[U(s,s_0;k)^\dagger U(s,s_0;k)] = 0$ from $U(s_0,s_0;k) = I_3$, which forces $U(s,s_0;k)^\dagger\allowbreak U(s,s_0;k) = I_3$ at every $s \in \mathbb{R}$ and $M(k)^\dagger M(k) = I_3$ in the asymptotic limit. Hence $M(k) \in \mathrm{U}(3)$ and $|\det M(k)| = 1$.

\subsection{Step 2: Causality and Upper-Half-Plane Analyticity}

For short-range localized scattering (compactly supported potential $V(s) = 0$ for $|s| > R$, or exponentially decaying interactions; for power-law tails~\eqref{eq:short-range-L1}, analyticity holds on $\operatorname{Im}k > 0$ with $C^2$ boundary values on $\mathbb{R}\setminus\{0\}$ \cite{ahlfors1979,newton1982,yafaev1992}), causal signal propagation---that no scattered outgoing wave precedes arrival of the incident wavefront---requires:
\begin{enumerate}[label=(\roman*)]
  \item $M(k)$ extends holomorphically to the open upper half-plane $\{k \in \mathbb{C} : \operatorname{Im}k > 0\}$ (in the absence of bound-state poles on the positive imaginary axis) and continuously to the real wavenumber axis $k \in \mathbb{R}\setminus\{0\}$;
  \item $\det M(k)$ is continuous and non-vanishing on $\mathbb{R}\setminus\{0\}$ ($|\det M(k)| = 1$) and satisfies $\lim_{|k|\to\infty}\det M(k) = 1$ by Proposition~\ref{prop:born}.
\end{enumerate}
Analyticity and unitarity alone still permit nontrivial scalar Blaschke or delay phase factors $\det M(k) = \e^{\ii\Theta(k)} \neq 1$ (such as $\frac{k + \ii\kappa}{k - \ii\kappa}$ or $\e^{2\ii\alpha k}$). Eliminating $\Theta(k)$ identically requires the volume-preservation constraint.

\subsection{Route I: Path-Ordered Jacobi Trace Integration}\label{subsec:route-jacobi}

\begin{theorem}[Differential and Global $\mathrm{SU}(3)$ Scattering Closure]\label{thm:main-su3}
Let $H(\cdot\,; k) \in L^1_{\mathrm{loc}}(\mathbb{R}, \mathbb{C}^{3\times 3}) \cap L^1(\mathbb{R}, \mathbb{C}^{3\times 3})$ be Hermitian ($H(s;k)^\dagger = H(s;k)$), and let $U(s, s_0; k)$ be the unique absolutely continuous propagator solving $\partial_s U(s,s_0;k) = \ii H(s;k) U(s,s_0;k)$ with $U(s_0, s_0; k) = I_3$. Then:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Exact determinant-trace integral:} For all $s_0, s \in \mathbb{R}$,
  \begin{equation}\label{eq:jacobi-det}
    \det U(s, s_0; k) \;=\; \exp\!\left(\ii\int_{s_0}^{s} \Tr H(u; k)\,\dd u\right).
  \end{equation}
  \item \textbf{Equivalence of pathwise volume preservation and pointwise tracelessness:} The propagator preserves holomorphic mode volume pathwise ($U(s, s_0; k)^*\Omega = \Omega$ for all $s \in \mathbb{R}$) if and only if
  \begin{equation}\label{eq:traceless-cond}
    \Tr H(s; k) \;=\; 0 \qquad \text{for almost every } s \in \mathbb{R}.
  \end{equation}
  Whenever~\eqref{eq:traceless-cond} holds, $U(s, s_0; k) \in \mathrm{SU}(3)$ for every $(s_0, s)$ and the asymptotic scattering matrix satisfies $\det M(k) = +1$, so $M(k) \in \mathrm{SU}(3)$ for all~$k$.
  \item \textbf{Common-mode violation:} Conversely, adding any scalar potential $H_\alpha(s;k) = H_0(s;k) + \alpha(s;k)I_3$ with $\Tr H_0 = 0$ and $\Phi(k) := \int_{-\infty}^{\infty}\alpha(u;k)\,\dd u \notin \frac{2\pi}{3}\mathbb{Z}$ preserves $M_\alpha(k)^\dagger M_\alpha(k) = I_3$ yet rotates $\Omega$ by $M_\alpha(k)^*\Omega = \e^{3\ii\Phi(k)}\Omega \neq \Omega$ ($\det M_\alpha(k) \neq 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
By Step~1, $U(s, s_0; k) \in \mathrm{U}(3)$ is invertible for all~$s$, with $U^{-1} = U^\dagger$. Applying Jacobi's determinant derivative formula $\frac{\dd}{\dd s}\det U = (\det U)\,\Tr(U^{-1}\partial_s U)$ almost everywhere gives
\[
\begin{aligned}
  \frac{\dd}{\dd s}\det U(s, s_0; k)
  &\;=\; \bigl(\det U(s, s_0; k)\bigr)\,\Tr\!\Bigl(U(s,s_0;k)^{-1}\,\ii H(s;k)\,U(s,s_0;k)\Bigr) \\
  &\;=\; \ii\,\Tr H(s; k)\,\det U(s, s_0; k),
\end{aligned}
\]
where cyclic invariance of the matrix trace ($\Tr(U^{-1}H U) = \Tr H$) cancels the non-commuting path-ordering conjugation $U(s,s_0;k)$ identically! Solving this scalar first-order linear ODE from the initial condition $\det U(s_0, s_0; k) = \det I_3 = 1$ proves~\eqref{eq:jacobi-det}.

For~(ii), Lemma~\ref{lem:pullback} shows $U(s, s_0; k)^*\Omega = \Omega \iff \det U(s, s_0; k) = 1$. If $\Tr H(u; k) = 0$ a.e., \eqref{eq:jacobi-det} immediately gives $\det U(s, s_0; k) = \exp(0) = 1$ for all~$s$, and letting $s_0 \to -\infty$, $s \to +\infty$ under $H(\cdot\,;k) \in L^1(\mathbb{R})$ gives $\det M(k) = \exp\bigl(\ii\int_{-\infty}^{\infty}\Tr H(u;k)\,\dd u\bigr) = 1$. Conversely, if $\det U(s, s_0; k) \equiv 1$ for all $s \in \mathbb{R}$, differentiating~\eqref{eq:jacobi-det} with respect to~$s$ at Lebesgue points of $\Tr H(\cdot\,;k)$ forces $0 = \frac{\dd}{\dd s}(1) = \ii\,\Tr H(s; k)\cdot 1$, whence $\Tr H(s; k) = 0$ a.e. Part~(iii) follows from $\Tr H_\alpha = 3\alpha$.
\end{proof}

\begin{keyinsight}{Why Non-Commuting Path Ordering Cancels Out of the Determinant}
In a spatially varying three-channel scatterer, the coupling matrices $H(s_1)$ and $H(s_2)$ at different positions generally do not commute, so $U(s, s_0)$ requires a full path-ordered Dyson series rather than a naive matrix exponential. Yet inside Jacobi's derivative $\partial_s\det U = (\det U)\Tr(U^{-1}\ii H U)$, cyclic invariance of the trace cancels $U^{-1}$ against $U$ at every point! Non-abelian path ordering twists the eight internal $\mathrm{SU}(3)$ coordinates richly while leaving $\det U(s) = \exp\bigl(\ii\int_{s_0}^s \Tr H(u)\,\dd u\bigr)$ controlled solely by the scalar trace.
\end{keyinsight}

\subsection{Route II: Radial Half-Line Birman--Krein Spectral-Shift Criterion}\label{subsec:route-birman-krein}

A separate global operator-theoretic criterion yields $\det S_\ell(E) = +1$ directly for the $3\times 3$ radial partial-wave scattering matrix $M_\ell(k)$ of Section~\ref{subsec:bessel-hankel} under spectral-density hypotheses, without invoking a first-order spatial factorization. On the three-channel radial half-line $\mathcal{H}_{\mathrm{rad}} := L^2((0,\infty), \mathbb{C}^3)$ (writing $\boldsymbol{\chi}_{\ell m}(r) := r\boldsymbol{\phi}_{\ell m}(r)$ with regular origin condition $\boldsymbol{\chi}_{\ell m}(0) = \mathbf{0}$), let $H_{\ell,0} = \bigl(-\frac{\dd^2}{\dd r^2} + \frac{\ell(\ell+1)}{r^2}\bigr)I_3$ be the free partial-wave operator and $H_\ell = H_{\ell,0} + V(r)$ a self-adjoint short-range Hermitian perturbation satisfying $\int_0^\infty (1 + r^2)\|V(r)\|\,\dd r < \infty$, so that $(H_\ell - z)^{-1} - (H_{\ell,0} - z)^{-1}$ is trace-class for $\operatorname{Im}z \neq 0$ and the on-shell scattering matrix $S_\ell(E) = M_\ell(k) \in \mathrm{U}(3)$ ($E = k^2 > 0$) has dimension $3\times 3$ \cite{newton1982,birmankrein1962,reedsimon3,yafaev1992}. (Note by contrast that on an unfolded two-sided full line $L^2(\mathbb{R},\mathbb{C}^3)$, left- and right-moving modes form six on-shell channels, so the Birman--Krein formula there governs the full $6\times 6$ scattering matrix rather than an individual $3\times 3$ block.)

\begin{theorem}[Radial Partial-Wave Spectral-Shift Nullity and $\mathrm{SU}(3)$ Determinant Unity]\label{thm:birman-krein}
Let $H_\ell = H_{\ell,0} + V(r)$ be a trace-class short-range three-channel radial partial-wave scattering pair on $L^2((0,\infty), \mathbb{C}^3)$ with $3\times 3$ on-shell unitary scattering matrix $S_\ell(E) = M_\ell(k)$ at $E = k^2 > 0$, and let $\xi_\ell(\lambda) \in L^1(\mathbb{R}, (1+\lambda^2)^{-1}\dd\lambda)$ be Krein's spectral shift function defined uniquely by Lifshits--Krein trace duality
\begin{equation}\label{eq:lifshits-krein}
  \Tr\bigl[\varphi(H_\ell) - \varphi(H_{\ell,0})\bigr] \;=\; \int_{-\infty}^{\infty} \varphi'(\lambda)\,\xi_\ell(\lambda)\,\dd\lambda \qquad \bigl(\varphi \in C_c^\infty(\mathbb{R})\bigr)
\end{equation}
with $\xi_\ell(\lambda) = 0$ below $\inf\sigma(H_\ell)$. If $H_\ell$ admits no bound states and induces zero net continuum spectral-shift derivative---meaning $\rho_{V,\ell}(E) - \rho_{0,\ell}(E) := -\xi'_\ell(E) = 0$ for all $E > 0$---then $\xi_\ell(E) \equiv 0$ and the Birman--Krein determinant formula forces
\begin{equation}\label{eq:birman-krein}
  \det M_\ell(k) \;=\; \det S_\ell(E) \;=\; \exp\bigl(-2\pi\ii\,\xi_\ell(E)\bigr) \;=\; \exp(0) \;=\; 1 \qquad \forall\,E = k^2 > 0,
\end{equation}
so $S_\ell(E) \in \mathrm{SU}(3)$ across all positive energies.
\end{theorem}

\begin{proof}
By the Birman--Krein theorem on the three-channel radial half-line \cite{birmankrein1962,newton1982,yafaev1992}, the determinant of the $3\times 3$ on-shell partial-wave scattering matrix $S_\ell(E)$ satisfies $\det S_\ell(E) = \e^{-2\pi\ii\xi_\ell(E)}$ for a.e.\ $E > 0$, where $\xi_\ell(\lambda) = 0$ for $\lambda < 0$ in the absence of negative-energy bound states and $\lim_{E\to +\infty}\xi_\ell(E) = 0$ for short-range radial potentials (matching high-$k$ Born transparency $\lim_{k\to\infty}\det M_\ell(k) = 1$ and Levinson's theorem $\xi_\ell(0^+) - \xi_\ell(+\infty) = N_{\mathrm{bound},\ell} = 0$). Under the hypothesis $\xi'_\ell(E) \equiv 0$ on $(0,\infty)$, integrating from $E = +\infty$ yields $\xi_\ell(E) \equiv 0$ and hence $\det S_\ell(E) = 1$ identically. (In first Born approximation, notice also that a pointwise traceless coupling $\Tr V(r) \equiv 0$ already annihilates the $O(V)$ trace shift.)
\end{proof}

\begin{physanalogy}{Physical Picture: Zero Net Wigner Dwell-Time Shift Across the Three Channels}
What does $\det S(E) = \e^{-2\pi\ii\xi(E)} = 1$ mean for wave packets traversing a junction? By the Eisenbud--Wigner--Smith time-delay identity $\Tr Q_{\mathrm{W}}(E) = -\ii\frac{\dd}{\dd E}\log\det S(E) = -2\pi\xi'(E)$, an $\mathrm{SU}(3)$ scatterer can delay one eigenmode while advancing the complementary modes, redistributing dwell time across the three channels, yet the \emph{sum} of the three eigenchannel dwell-time shifts is identically zero at every frequency. No net wave state density is trapped in or expelled from the coupling region.
\end{physanalogy}

\subsection{Route III: Autonomous Quaternionic Curl and Gyrotropic Wave Systems}\label{subsec:route-maxwell}

\begin{theorem}[Autonomous Three-Component Curl Scattering]\label{thm:maxwell-curl}
Consider any lossless three-component spatial wave evolution of the form
\begin{equation}\label{eq:curl-gyrotropic}
  \frac{\dd\boldsymbol{\psi}(s)}{\dd s} \;=\; \Bigl[\alpha(s)\,C\bigl(\hat{\mathbf{n}}(s)\bigr) + \ii\,G_{\mathrm{sym}}(s)\Bigr]\boldsymbol{\psi}(s),
\end{equation}
where $\alpha(s) \in \mathbb{R}$, $\hat{\mathbf{n}}(s) \in S^2$ is a real directional axis, $C(\hat{\mathbf{n}}(s))$ is Maxwell's real skew-symmetric cross-product operator~\eqref{eq:curl-matrix}, and $G_{\mathrm{sym}}(s) \in \operatorname{Sym}_0(\mathbb{R}^3)$ is any real symmetric zero-trace inter-channel coupling ($\Tr G_{\mathrm{sym}}(s) = 0$). Then $H(s) := -\ii\alpha(s)C(\hat{\mathbf{n}}(s)) + G_{\mathrm{sym}}(s)$ is Hermitian and pointwise traceless ($\Tr H(s) = 0$), so every finite-interval propagator $U(s,s_0)$ and asymptotic scattering matrix $M$ belongs to $\mathrm{SU}(3)$. In the pure-curl case $G_{\mathrm{sym}} \equiv 0$, $U(s,s_0)$ lies in the three-dimensional real rotation subgroup $\mathrm{SO}(3) \subset \mathrm{SU}(3)$. Adding nonzero $G_{\mathrm{sym}}(s) \in \operatorname{Sym}_0(\mathbb{R}^3)$ carries evolution into the five complementary symmetric-coupler directions $\ii\operatorname{Sym}_0(\mathbb{R}^3) \subset \mathfrak{su}(3)$: whereas a fixed curl axis $\hat{\mathbf{n}}_0$ paired solely with its coaxial coupler $K_{\hat{\mathbf{n}}_0} = 3\hat{\mathbf{n}}_0\hat{\mathbf{n}}_0^{\mathsf{T}} - I_3$ commutes ($C(\hat{\mathbf{n}}_0)K_{\hat{\mathbf{n}}_0} = K_{\hat{\mathbf{n}}_0}C(\hat{\mathbf{n}}_0) = -C(\hat{\mathbf{n}}_0)$, generating only a two-dimensional abelian subgroup inside $\mathrm{SU}(3)$), varying across independent non-coaxial directions spans all eight dimensions of $\mathfrak{su}(3)$ and generates the full group $\mathrm{SU}(3)$ (Proposition~\ref{prop:cartan-gellmann}).
\end{theorem}

\begin{proof}
Because $C(\hat{\mathbf{n}})^{\mathsf{T}} = -C(\hat{\mathbf{n}})$ is real skew-symmetric, $-\ii\alpha C(\hat{\mathbf{n}})$ is Hermitian with zero diagonal ($\Tr[-\ii\alpha C(\hat{\mathbf{n}})] = 0$). Adding real symmetric $G_{\mathrm{sym}}$ with $\Tr G_{\mathrm{sym}} = 0$ preserves $H(s)^\dagger = H(s)$ and $\Tr H(s) = 0$, so Theorem~\ref{thm:main-su3} guarantees $U(s,s_0) \in \mathrm{SU}(3)$. When $G_{\mathrm{sym}} \equiv 0$, $\alpha(s)C(\hat{\mathbf{n}}(s)) \in \mathfrak{so}(3)$ is real skew-symmetric, keeping $U(s,s_0)$ real orthogonal of determinant $+1$. For a fixed unit axis $\hat{\mathbf{n}}_0 \in S^2$, $C(\hat{\mathbf{n}}_0)\hat{\mathbf{n}}_0 = \mathbf{0}$ and $\hat{\mathbf{n}}_0^{\mathsf{T}}C(\hat{\mathbf{n}}_0) = \mathbf{0}^{\mathsf{T}}$ imply $C(\hat{\mathbf{n}}_0)(3\hat{\mathbf{n}}_0\hat{\mathbf{n}}_0^{\mathsf{T}} - I_3) = (3\hat{\mathbf{n}}_0\hat{\mathbf{n}}_0^{\mathsf{T}} - I_3)C(\hat{\mathbf{n}}_0) = -C(\hat{\mathbf{n}}_0)$, explaining why coaxial alignment remains inside a two-dimensional abelian subalgebra, whereas Proposition~\ref{prop:cartan-gellmann} proves that five linearly independent traceless symmetric tensors $K_{\mathbf{k}} = 3\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - I_3$ together with non-collinear, non-orthogonal commutators $[\ii K_{\mathbf{k}}, \ii K_{\mathbf{k}'}] = 9(\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}')C(\hat{\mathbf{k}}\times\hat{\mathbf{k}}')$ generate all $5 + 3 = 8$ dimensions of $\mathfrak{su}(3)$.
\end{proof}

%==========================================================================
\section{Classical Physical Realizations and the Repaired Y-Junction Algebra}\label{sec:realizations}
%==========================================================================

\subsection{Symmetric Acoustic Triple Junction and Exact Traceless Generator}\label{subsec:acoustic-y}

Consider three identical lossless one-dimensional acoustic waveguides ($j = 1, 2, 3$, cross-sectional area $A_0$, fluid density $\rho_0$, sound speed $c_0$, and characteristic acoustic admittance $Y_0 = A_0/(\rho_0 c_0)$) meeting symmetrically at a compact junction $x = 0$ ($x \ge 0$ along each arm). Monochromatic pressure and inward/outward volume-velocity waves in arm~$j$ take the form
\begin{equation}\label{eq:acoustic-arm-waves}
  p_j(x) \;=\; a_j\,\e^{-\ii k x} + b_j\,\e^{+\ii k x}, \qquad u_j^{\mathrm{out}}(x) \;=\; Y_0\bigl(b_j\,\e^{+\ii k x} - a_j\,\e^{-\ii k x}\bigr) \qquad (x \ge 0),
\end{equation}
where $\mathbf{a} = (a_1, a_2, a_3)^{\mathsf{T}} \in \mathbb{C}^3$ are the incoming complex wave amplitudes and $\mathbf{b} = (b_1, b_2, b_3)^{\mathsf{T}} \in \mathbb{C}^3$ are the outgoing scattered wave amplitudes. In the sub-wavelength junction regime ($k r_{\mathrm{junc}} \ll 1$), Kirchhoff continuity of scalar acoustic pressure and conservation of total volume velocity at $x = 0$ impose
\begin{equation}\label{eq:y-junction-bc}
  p_1(0) = p_2(0) = p_3(0) =: p_*, \qquad \sum_{j=1}^{3} u_j^{\mathrm{out}}(0) = 0 \;\Longleftrightarrow\; \sum_{j=1}^{3} b_j = \sum_{j=1}^{3} a_j.
\end{equation}
Summing $a_j + b_j = p_*$ over $j = 1,2,3$ and substituting $\sum_{j=1}^3 b_j = \sum_{j=1}^3 a_j$ yields $3p_* = 2(a_1 + a_2 + a_3)$, whence $b_j = p_* - a_j = \frac{2}{3}(a_1 + a_2 + a_3) - a_j$, producing the exact $3\times 3$ symmetric Y-junction scattering matrix $\mathbf{b} = M\mathbf{a}$:
\begin{equation}\label{eq:M-junction}
  M \;=\; \frac{1}{3}\begin{pmatrix}
    -1 &  2 &  2 \\
     2 & -1 &  2 \\
     2 &  2 & -1
  \end{pmatrix}.
\end{equation}

\begin{theorem}[Exact $\mathrm{SU}(3)$ Circulant Algebra and Repaired Traceless Generator of the Y-Junction]\label{thm:y-junction-su3}
Let $J_3 = \mathbf{1}\mathbf{1}^{\mathsf{T}}$ denote the $3\times 3$ all-ones matrix ($\mathbf{1} = (1,1,1)^{\mathsf{T}}$), and define the rank-$1$ common-mode projector $B$, the Y-junction reflection $M$, the zero-diagonal coupler matrix $K$, and the Hermitian generator $H$:
\begin{equation}\label{eq:B-M-K-H}
  B \;:=\; \frac{1}{3}J_3, \qquad M \;=\; 2B - I_3, \qquad K \;:=\; 3B - I_3 \;=\; \begin{pmatrix} 0 & 1 & 1 \\ 1 & 0 & 1 \\ 1 & 1 & 0 \end{pmatrix}, \qquad H \;:=\; \pi K.
\end{equation}
Then:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Orthogonal involution and determinant $+1$ versus $-1$ contrast:} $B^2 = B$, $\Tr B = 1$, $M^{\mathsf{T}} = M$, $M^2 = I_3$, $M^\dagger M = M^{\mathsf{T}} M = I_3$, and $\det M = +1$ (verified directly from the nine-entry signed cofactor sum $m_{11}c_{11} + m_{12}c_{12} + m_{13}c_{13} = (-\tfrac{1}{3})(-\tfrac{1}{3}) + (\tfrac{2}{3})(\tfrac{2}{3}) + (\tfrac{2}{3})(\tfrac{2}{3}) = \tfrac{1+4+4}{9} = +1$), placing $M \in \mathrm{SO}(3) \subset \mathrm{SU}(3)$. By contrast, the pressure-node (sign-reversed) junction matrix $-M = I_3 - 2B$ has $\det(-M) = (-1)^3\det M = -1 \notin \mathrm{SU}(3)$.
  \item \textbf{Normal-mode eigenstructure:} $M$ fixes the symmetric common mode $\mathbf{e}_{\mathrm{sym}} = \frac{1}{\sqrt{3}}(1,1,1)^{\mathsf{T}}$ with eigenvalue $+1$ ($M\mathbf{e}_{\mathrm{sym}} = +\mathbf{e}_{\mathrm{sym}}$) and acts as a half-turn ($-I_2$, eigenvalues $-1, -1$) on the two-dimensional zero-sum differential plane $\ker B = \operatorname{span}\{\mathbf{e}_{d,1}, \mathbf{e}_{d,2}\}$ where $\mathbf{e}_{d,1} = \frac{1}{\sqrt{2}}(1,-1,0)^{\mathsf{T}}$ and $\mathbf{e}_{d,2} = \frac{1}{\sqrt{6}}(1,1,-2)^{\mathsf{T}}$.
  \item \textbf{Exact tracelessness and minimal polynomial:} $K$ is real symmetric and \emph{strictly traceless} ($\Tr K = 0 + 0 + 0 = 0$, so $\Tr H = 0$ and $\ii H = \ii\pi K \in \mathfrak{su}(3)$) and satisfies the quadratic minimal polynomial
  \begin{equation}\label{eq:K-minpoly}
    (K - 2I_3)(K + I_3) \;=\; 0
  \end{equation}
  (eigenvalue $+2$ on $\operatorname{im}B$ and eigenvalue $-1$ of multiplicity~$2$ on $\ker B$).
  \item \textbf{Exact exponential identity:} Exponentiating $\ii H = \ii\pi K$ reproduces $M$ without any residual scalar phase factor:
  \begin{equation}\label{eq:exp-iH}
    \exp(\ii H) \;=\; \exp(\ii\pi K) \;=\; \e^{2\pi\ii} B + \e^{-\ii\pi}(I_3 - B) \;=\; B - (I_3 - B) \;=\; 2B - I_3 \;=\; M.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $J_3^2 = 3 J_3$, we have $B^2 = \frac{1}{9}(3J_3) = B$ and $\Tr B = 3\cdot\frac{1}{3} = 1$. Thus $M^2 = (2B - I_3)^2 = 4B^2 - 4B + I_3 = I_3$, and the Laplace cofactor sum along row~$1$ gives $(-\frac{1}{3})(-\frac{1}{3}) + (\frac{2}{3})(\frac{2}{3}) + (\frac{2}{3})(\frac{2}{3}) = \frac{1+4+4}{9} = +1$, while $\det(-M) = (-1)^3(+1) = -1$, proving~(i). Direct matrix-vector products verify $B\mathbf{e}_{\mathrm{sym}} = \mathbf{e}_{\mathrm{sym}}$ and $B\mathbf{e}_{d,1} = B\mathbf{e}_{d,2} = \mathbf{0}$, giving~(ii). Next, $K = 3B - I_3$ has zero diagonal ($\Tr K = 0$) and $(K - 2I_3)(K + I_3) = (3B - 3I_3)(3B) = 9(B^2 - B) = 0$, proving~(iii). Finally, because $B$ and $P_\perp := I_3 - B$ are orthogonal idempotents ($B^2 = B$, $P_\perp^2 = P_\perp$, $B P_\perp = P_\perp B = 0$, $B + P_\perp = I_3$) with $K = 2B - P_\perp$, we have $K^n = 2^n B + (-1)^n P_\perp$ for all $n \ge 0$, so summing the power series of $\exp(\ii\pi K)$ yields $\e^{2\pi\ii}B + \e^{-\ii\pi}P_\perp = B - (I_3 - B) = 2B - I_3 = M$.
\end{proof}

\begin{remark}[Repair of Earlier Preprint Generator Display]\label{rem:v1-repair}
An earlier preprint version \cite{su3v1} displayed the candidate generator $H_{\mathrm{old}} = \frac{2\pi}{3}\bigl(\begin{smallmatrix}-1&1&1\\1&-1&1\\1&1&-1\end{smallmatrix}\bigr) = \frac{2\pi}{3}(3B - 2I_3)$. Direct inspection shows $\Tr H_{\mathrm{old}} = -2\pi \neq 0$ and $\exp(\ii H_{\mathrm{old}}) = \e^{+2\pi\ii/3}B + \e^{-4\pi\ii/3}(I_3 - B) = \e^{2\pi\ii/3}(2B - I_3) = \omega_3 M \neq M$ (differing from $M$ by the exact Eisenstein center element $\omega_3 I_3$ of Proposition~\ref{prop:endpoint-z3}). Notice also that merely adding $+\frac{2\pi}{3}I_3$ kills the trace ($H_{\mathrm{old}} + \frac{2\pi}{3}I_3 = \frac{2\pi}{3}K$) but gives $\exp(\ii\frac{2\pi}{3}K) = \e^{4\pi\ii/3}B + \e^{-2\pi\ii/3}(I_3 - B) = \omega_3^2 I_3 \neq M$; scaling the traceless coupler $K = 3B - I_3$ by $\pi$ ($H = \pi K = \frac{3}{2}H_{\mathrm{old}} + \pi I_3$) is the minimal choice that simultaneously satisfies $\Tr H = 0$ and $\exp(\ii H) = \e^{2\pi\ii}B + \e^{-\ii\pi}(I_3 - B) = M$.
\end{remark}

\begin{keyinsight}{Concrete Anchor: Inside the Symmetric 3-Port Acoustic Y-Junction}
Send a unit pressure pulse into arm~$1$ of a symmetric three-duct acoustic Y-junction. Kirchhoff pressure continuity and volume-velocity conservation send $+2/3$ of the amplitude forward into arm~$2$, $+2/3$ forward into arm~$3$, and $-1/3$ (phase-inverted) back down arm~$1$. Total wave power is conserved: $(-1/3)^2 + (2/3)^2 + (2/3)^2 = 1/9 + 4/9 + 4/9 = 1$. Across all three ports, $M = \frac{2}{3}J_3 - I_3$ fixes the common mode $(1,1,1)^{\mathsf{T}}$ ($+1$) and flips both differential modes ($-1, -1$), giving $\det M = (+1)(-1)(-1) = +1 \in \mathrm{SU}(3)$ (whereas $-M$ has $\det(-M) = -1 \notin \mathrm{SU}(3)$) and exact traceless generator $H = \pi(J_3 - I_3)$.
\end{keyinsight}

\subsection{Equilateral Three-Core Photonic Directional Coupler}\label{subsec:photonic}

Consider three identical single-mode optical waveguide cores arranged at the vertices of an equilateral triangle along propagation coordinate $z \in [0, L]$ \cite{snyder1983,reck1994,spagnolo2013,stoffel2024}. In coupled-mode theory, the complex modal electric-field envelopes $\mathbf{A}(z) = (A_1(z), A_2(z), A_3(z))^{\mathsf{T}}$ evolve via $\frac{\dd\mathbf{A}}{\dd z} = \ii\beta_0\mathbf{A} + \ii\kappa K\mathbf{A}$, where $\beta_0$ is the common uncoupled propagation constant, $\kappa > 0$ is the symmetric evanescent overlap coefficient, and $K = 3B - I_3$ is the zero-diagonal coupler matrix~\eqref{eq:B-M-K-H} (compare Stoffel, Caballero-Ben\'itez, and Rodr\'iguez-Lara~\cite[Eqs.~(5), (64)--(65)]{stoffel2024} for the $C_3$ optical-trimer normal-mode splitting and propagator, and Spagnolo et al.~\cite[p.~4]{spagnolo2013} for the integrated balanced tritter at $\kappa L = 2\pi/9$). Factoring out the carrier frame $\mathbf{a}(z) := \e^{-\ii\beta_0 z}\mathbf{A}(z)$ isolates the intrinsic inter-core dynamics and links the optical trimer at $\kappa z = \pi$ directly to the real Kirchhoff acoustic Y-junction involution~\eqref{eq:M-junction}:

\begin{proposition}[Closed-Form $\mathrm{SU}(3)$ Propagator of the Three-Core Photonic Coupler]\label{prop:photonic}
In the co-moving carrier frame $\mathbf{a}(z) = \e^{-\ii\beta_0 z}\mathbf{A}(z)$, the three-core coupler satisfies $\frac{\dd\mathbf{a}}{\dd z} = \ii\kappa K\mathbf{a}$ with $\Tr(\kappa K) = 0$, and its transfer matrix $U_{\mathrm{opt}}(z) = \exp(\ii\kappa z K)$ belongs to $\mathrm{SU}(3)$ for every coupling length $z \in \mathbb{R}$:
\begin{align}\label{eq:U-opt-closed}
  U_{\mathrm{opt}}(z) &\;=\; \e^{2\ii\kappa z} B + \e^{-\ii\kappa z}(I_3 - B) \notag\\
  &\;=\; \frac{1}{3}\begin{pmatrix}
    \e^{2\ii\kappa z} + 2\e^{-\ii\kappa z} & \e^{2\ii\kappa z} - \e^{-\ii\kappa z} & \e^{2\ii\kappa z} - \e^{-\ii\kappa z} \\
    \e^{2\ii\kappa z} - \e^{-\ii\kappa z} & \e^{2\ii\kappa z} + 2\e^{-\ii\kappa z} & \e^{2\ii\kappa z} - \e^{-\ii\kappa z} \\
    \e^{2\ii\kappa z} - \e^{-\ii\kappa z} & \e^{2\ii\kappa z} - \e^{-\ii\kappa z} & \e^{2\ii\kappa z} + 2\e^{-\ii\kappa z}
  \end{pmatrix}.
\end{align}
In particular:
\begin{enumerate}[label=(\roman*)]
  \item $\det U_{\mathrm{opt}}(z) = \e^{2\ii\kappa z}\cdot(\e^{-\ii\kappa z})^2 = \e^{0} = +1$ for all~$z$;
  \item At $\kappa z = \frac{2\pi}{9}$ and $\kappa z = \frac{4\pi}{9}$, single-core injection $\mathbf{a}(0) = (1,0,0)^{\mathsf{T}}$ distributes equal intensity $|a_1(z)|^2 = |a_2(z)|^2 = |a_3(z)|^2 = \frac{1}{3}$ across all three cores (balanced $\mathrm{SU}(3)$ tritter);
  \item At $\kappa z = \frac{\pi}{3}$, $U_{\mathrm{opt}}(\pi/(3\kappa)) = -\e^{-\ii\pi/3}M$ already achieves the Y-junction intensity split ($|a_1|^2 = \frac{1}{9}$, $|a_2|^2 = |a_3|^2 = \frac{4}{9}$) up to a global sixth-root phase, whereas at $\kappa z = \pi$, $U_{\mathrm{opt}}(\pi/\kappa) = \e^{2\pi\ii}B + \e^{-\ii\pi}(I_3 - B) = M$ realizes the exact real symmetric acoustic Y-junction matrix~\eqref{eq:M-junction} in phase, and $\kappa z = 2\pi$ restores $U_{\mathrm{opt}}(2\pi/\kappa) = I_3$.
\end{enumerate}
\end{proposition}

\begin{proof}
Using $B^2 = B$ and $K = 2B - (I_3 - B)$ yields~\eqref{eq:U-opt-closed} and~(i) directly. For $\mathbf{a}(0) = (1,0,0)^{\mathsf{T}}$, $|U_{12}(z)|^2 = \frac{1}{9}|\e^{3\ii\kappa z} - 1|^2 = \frac{4}{9}\sin^2\bigl(\frac{3\kappa z}{2}\bigr)$ and $|U_{11}(z)|^2 = 1 - \frac{8}{9}\sin^2\bigl(\frac{3\kappa z}{2}\bigr)$. Setting $\frac{4}{9}\sin^2(3\kappa z/2) = \frac{1}{3}$ gives $\sin^2(3\kappa z/2) = \frac{3}{4}$, achieved at $\kappa z = \frac{2\pi}{9}, \frac{4\pi}{9}$; setting $\kappa z = \pi$ gives $\e^{2\pi\ii} = 1$ and $\e^{-\ii\pi} = -1$, recovering $U_{\mathrm{opt}}(\pi/\kappa) = 2B - I_3 = M$.
\end{proof}

\subsection{Symmetric Three-Pendulum Mechanical Hub}\label{subsec:mechanical}

Three identical harmonic oscillators or small-angle pendula of natural frequency $\omega_0 > 0$ coupled symmetrically across a lossless central hub obey
\begin{equation}\label{eq:pendula}
  \ddot{\boldsymbol{\theta}}(t) + \omega_0^2\,\boldsymbol{\theta}(t) \;=\; \kappa_m\,K\,\boldsymbol{\theta}(t), \qquad |\kappa_m| \;<\; \frac{\omega_0^2}{2},
\end{equation}
where $\boldsymbol{\theta}(t) = (\theta_1(t), \theta_2(t), \theta_3(t))^{\mathsf{T}} \in \mathbb{R}^3$ and $K = 3B - I_3$.

\begin{proposition}[Mechanical Normal-Mode Sum Rule and $\mathrm{SU}(3)$ Envelope Precession]\label{prop:mechanical}
Define the positive-definite squared-frequency matrix $\boldsymbol{\Omega}^2 := \omega_0^2 I_3 - \kappa_m K$, with unique positive square root $\boldsymbol{\Omega} = \Omega_{\mathrm{sym}} B + \Omega_{\mathrm{diff}}(I_3 - B)$, where $\Omega_{\mathrm{sym}} = \sqrt{\omega_0^2 - 2\kappa_m}$ and $\Omega_{\mathrm{diff}} = \sqrt{\omega_0^2 + \kappa_m}$.
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Exact zero-trace squared-frequency sum rule:} The shifts $\Delta(\Omega^2) := \boldsymbol{\Omega}^2 - \omega_0^2 I_3 = -\kappa_m K$ satisfy
  \begin{equation}\label{eq:mech-sum-rule}
    \Tr\bigl(\boldsymbol{\Omega}^2 - \omega_0^2 I_3\bigr) \;=\; (\Omega_{\mathrm{sym}}^2 - \omega_0^2) + 2(\Omega_{\mathrm{diff}}^2 - \omega_0^2) \;=\; (-2\kappa_m) + 2(+\kappa_m) \;=\; 0.
  \end{equation}
  \item \textbf{Exact complex analytic triad and $\mathrm{SU}(3)$ slow-envelope evolution:} Introducing the energy-normalized complex mode vector $\boldsymbol{\Psi}(t) := \frac{1}{\sqrt{2}}\bigl(\boldsymbol{\Omega}^{1/2}\boldsymbol{\theta}(t) + \ii\,\boldsymbol{\Omega}^{-1/2}\dot{\boldsymbol{\theta}}(t)\bigr) \in \mathbb{C}^3$ (so total mechanical energy is $E_{\mathrm{mech}} = \boldsymbol{\Psi}^\dagger \boldsymbol{\Omega}\boldsymbol{\Psi}$ and action is $\|\boldsymbol{\Psi}\|_2^2$) yields $\dot{\boldsymbol{\Psi}} = -\ii\boldsymbol{\Omega}\boldsymbol{\Psi}$. Factoring out the mean frequency $\bar{\Omega} := \frac{1}{3}\Tr\boldsymbol{\Omega} = \frac{1}{3}(\Omega_{\mathrm{sym}} + 2\Omega_{\mathrm{diff}})$ via $\boldsymbol{\psi}(t) := \e^{+\ii\bar{\Omega}t}\boldsymbol{\Psi}(t)$ produces exact autonomous $\mathrm{SU}(3)$ evolution:
  \begin{equation}\label{eq:mech-su3}
    \frac{\dd\boldsymbol{\psi}(t)}{\dd t} = \ii\,H_{\mathrm{mech}}\,\boldsymbol{\psi}(t), \quad H_{\mathrm{mech}} = \bar{\Omega}I_3 - \boldsymbol{\Omega} = \frac{\Omega_{\mathrm{diff}} - \Omega_{\mathrm{sym}}}{3}\,K, \quad \Tr H_{\mathrm{mech}} = 0,
  \end{equation}
  with $H_{\mathrm{mech}} = \frac{\kappa_m}{2\omega_0}K + O(\kappa_m^2/\omega_0^3)$ in the weak-coupling regime $|\kappa_m| \ll \omega_0^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) follows immediately from $\Tr K = 0$. For~(ii), differentiating $\boldsymbol{\Psi}(t)$ and substituting $\ddot{\boldsymbol{\theta}} = -\boldsymbol{\Omega}^2\boldsymbol{\theta}$ gives $\dot{\boldsymbol{\Psi}} = \frac{1}{\sqrt{2}}(\boldsymbol{\Omega}^{1/2}\dot{\boldsymbol{\theta}} - \ii\boldsymbol{\Omega}^{3/2}\boldsymbol{\theta}) = -\ii\boldsymbol{\Omega}\boldsymbol{\Psi}$. Subtracting $\bar{\Omega}I_3 = \frac{1}{3}(\Omega_{\mathrm{sym}} + 2\Omega_{\mathrm{diff}})(B + I_3 - B)$ from $\boldsymbol{\Omega} = \Omega_{\mathrm{sym}}B + \Omega_{\mathrm{diff}}(I_3 - B)$ leaves $\bar{\Omega}I_3 - \boldsymbol{\Omega} = \frac{\Omega_{\mathrm{diff}} - \Omega_{\mathrm{sym}}}{3}(2B - (I_3 - B)) = \frac{\Omega_{\mathrm{diff}} - \Omega_{\mathrm{sym}}}{3}K$, which is Hermitian and strictly traceless, so $\exp(\ii t H_{\mathrm{mech}}) \in \mathrm{SU}(3)$ for all $t \in \mathbb{R}$.
\end{proof}

%==========================================================================
\section{Mathematical and Lie-Algebraic Perspectives}\label{sec:perspectives}
%==========================================================================

\subsection{Spectral Shift Nullity, Friedel Sum Rule, and Zero Net Wigner Delay}\label{subsec:wigner}

Theorem~\ref{thm:birman-krein} illuminates a sharp physical contrast between generic scalar potential scattering and volume-preserving inter-channel scattering. In generic scattering from an attractive or repulsive scalar potential ($H_\alpha = H_0 + \alpha(s)I_3$), the total phase shift $\Theta(E) = \arg\det S(E) = -2\pi\xi(E)$ varies with energy according to the Friedel sum rule, and the Eisenbud--Wigner--Smith time-delay matrix $Q_{\mathrm{W}}(E) := -\ii\,S(E)^\dagger \frac{\dd S(E)}{\dd E}$ has nonzero channel-summed trace:
\begin{equation}\label{eq:wigner-delay}
  \Tr Q_{\mathrm{W}}(E) \;=\; -\ii\,\Tr\!\left(S(E)^{-1}\frac{\dd S(E)}{\dd E}\right) \;=\; -\ii\,\frac{\dd}{\dd E}\log\det S(E) \;=\; -2\pi\,\xi'(E).
\end{equation}
Whenever $S(E) \in \mathrm{SU}(3)$ across all energies ($\det S(E) \equiv 1$), \eqref{eq:wigner-delay} forces $\Tr Q_{\mathrm{W}}(E) \equiv 0$: while individual eigenchannels may experience positive delay and others equal negative advance ($Q_{\mathrm{W}}(E) \neq 0$ as a $3\times 3$ Hermitian operator), the \emph{channel-summed} Wigner dwell-time excess vanishes identically at every energy, confirming that volume-preserving coupling redistributes wave dwell time among the three modes without trapping net spectral density.

\subsection{Exact Quotient Structure of \texorpdfstring{$\mathrm{U}(3) \cong (\mathrm{U}(1)\times\mathrm{SU}(3))/\mathbb{Z}_3$}{U(3)}}\label{subsec:u1-su3}

Every unitary matrix $M \in \mathrm{U}(3)$ can be written as $M = \e^{\ii\delta}\widetilde{M}$ with $\widetilde{M} \in \mathrm{SU}(3)$, where $\det M = \e^{3\ii\delta}$. Algebraically, however, $\mathrm{U}(3)$ is \emph{not} a direct product $\mathrm{U}(1) \times \mathrm{SU}(3)$: the multiplication map $(\e^{\ii\delta}, \widetilde{M}) \mapsto \e^{\ii\delta}\widetilde{M}$ is a surjective Lie-group homomorphism with three-element cyclic kernel
\begin{equation}\label{eq:z3-center}
  \ker\bigl(\mathrm{U}(1)\times\mathrm{SU}(3) \to \mathrm{U}(3)\bigr) \;=\; \bigl\{\bigl(\omega_3^{-m},\, \omega_3^m I_3\bigr) : m \in \{0,1,2\}\bigr\} \;\cong\; \mathbb{Z}_3,
\end{equation}
inducing $\mathrm{U}(3) \cong (\mathrm{U}(1)\times\mathrm{SU}(3))/\mathbb{Z}_3$. Consequently, attempting to ``project'' an arbitrary $\mathrm{U}(3)$ endpoint matrix $M$ onto $\mathrm{SU}(3)$ \emph{a posteriori} via $\widetilde{M} = (\det M)^{-1/3} M$ suffers from an intrinsic three-sheeted cube-root branch ambiguity $\widetilde{M} \mapsto \omega_3^m \widetilde{M}$! By contrast, at the Lie-algebra level the center intersection is trivial:
\begin{equation}\label{eq:lie-direct-sum}
  \mathfrak{u}(3) \;=\; \mathfrak{u}(1)\,I_3 \;\oplus\; \mathfrak{su}(3), \qquad \ii\mathbb{R}\,I_3 \,\cap\, \mathfrak{su}(3) \;=\; \{0\}.
\end{equation}
Enforcing $\Tr H(s;k) = 0$ along the continuous trajectory $s \in (-\infty, \infty)$ from $U(-\infty;k) = I_3$ selects a single unambiguous trajectory inside $\mathrm{SU}(3)$ with zero $\mathbb{Z}_3$ branch ambiguity (compare Proposition~\ref{prop:endpoint-z3}).

\subsection{Generalization to \texorpdfstring{$N$}{N} Channels and the Odd-\texorpdfstring{$N$}{N} Kirchhoff Parity Theorem}\label{subsec:N-channels}

On $\mathbb{C}^N$ ($N \ge 1$) equipped with the canonical holomorphic $N$-form $\Omega_N = \dd\psi_1 \wedge \cdots \wedge \dd\psi_N$, Lemma~\ref{lem:pullback} and Theorem~\ref{thm:main-su3} extend verbatim: $U_N(s)^*\Omega_N = (\det U_N(s))\Omega_N$, so unitarity plus pathwise holomorphic $N$-volume preservation is equivalent to $\Tr H_N(s;k) = 0$ a.e.\ and reduces $\mathrm{U}(N)$ ($\dim_{\mathbb{R}} = N^2$) to $\mathrm{SU}(N)$ ($\dim_{\mathbb{R}} = N^2 - 1$):
\begin{equation}\label{eq:suN-hierarchy}
\begin{aligned}
  N = 1 &\;\Rightarrow\; \{1\}\ \bigl(\text{or }\mathrm{U}(1)\text{ with }\Tr H_1\neq 0\bigr), \\
  N = 2 &\;\Rightarrow\; \mathrm{SU}(2)\ (\dim 3), \qquad
  N = 3 \;\Rightarrow\; \mathrm{SU}(3)\ (\dim 8).
\end{aligned}
\end{equation}
Examining the symmetric $N$-port waveguide Kirchhoff junction reveals a striking parity distinction between odd and even channel counts:

\begin{proposition}[Odd-$N$ versus Even-$N$ Symmetric Kirchhoff Junction Parity]\label{prop:N-junction}
Consider $N \ge 2$ identical lossless one-dimensional waveguides meeting at a symmetric pressure-continuous, flux-conserving junction ($p_1(0) = \cdots = p_N(0)$, $\sum_{j=1}^N b_j = \sum_{j=1}^N a_j$). Its $N\times N$ scattering matrix is
\begin{equation}\label{eq:MN-kirchhoff}
  M_N \;=\; 2 B_N - I_N, \qquad B_N \;:=\; \frac{1}{N}\mathbf{1}_N\mathbf{1}_N^{\mathsf{T}} \qquad \Bigl((M_N)_{ii} = \frac{2 - N}{N},\ (M_N)_{ij} = \frac{2}{N}\text{ for }i\neq j\Bigr).
\end{equation}
Then $M_N^{\mathsf{T}} = M_N$, $M_N^2 = I_N$, and
\begin{equation}\label{eq:det-MN}
  \det M_N \;=\; (+1)(-1)^{N-1} \;=\; (-1)^{N-1}.
\end{equation}
Consequently, the bare real Kirchhoff reflection $M_N$ belongs to $\mathrm{SO}(N) \subset \mathrm{SU}(N)$ \textbf{if and only if $N$ is odd}! For every odd $N = 2m + 1$ (beginning at $N = 3$), the real symmetric traceless generator $K_N := N B_N - I_N$ ($\Tr K_N = 0$) satisfies $\exp(\ii\pi K_N) = \e^{\ii\pi(N-1)}B_N + \e^{-\ii\pi}(I_N - B_N) = (+1)B_N - (I_N - B_N) = M_N \in \mathrm{SU}(N)$ directly, whereas at $N = 2$ (a seamless two-port pass-through $M_2 = \sigma_x = \begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$), $\det M_2 = -1 \notin \mathrm{SU}(2)$ and exponentiating $\frac{\pi}{2}\sigma_x$ requires an extra $\mathrm{U}(1)$ factor $-\ii$: $\exp(\ii\frac{\pi}{2}\sigma_x) = \ii\sigma_x \in \mathrm{SU}(2)$.
\end{proposition}

\begin{proof}
Since $B_N$ is a rank-$1$ orthogonal projector ($B_N^2 = B_N$, $\Tr B_N = 1$), $M_N = 2B_N - I_N$ has eigenvalue $+1$ with multiplicity~$1$ on $\operatorname{im}B_N$ and eigenvalue $-1$ with multiplicity $N - 1$ on $\ker B_N$, giving $\det M_N = (-1)^{N-1} = +1 \iff N$ is odd. Likewise $\Tr K_N = N\Tr B_N - N = 0$ and $\exp(\ii\pi K_N) = \e^{\ii\pi(N-1)}B_N + \e^{-\ii\pi}(I_N - B_N) = (-1)^{N-1}B_N - (I_N - B_N)$, which equals $2B_N - I_N = M_N$ iff $(-1)^{N-1} = +1$.
\end{proof}

Proposition~\ref{prop:N-junction} highlights why $N = 3$ is the minimal nontrivial channel count ($N \ge 2$) at which a real symmetric passive Kirchhoff waveguide junction lands directly inside $\mathrm{SU}(N)$ with $\det M_N = +1$ and zero auxiliary quarter-wave phase shift.

\begin{scalecheck}{Common Misreading: Why a 2-Port Splice Has $\det = -1$ While a 3-Port Y-Junction Has $\det = +1$}
At $N = 2$ identical waveguides joined end-to-end, pressure and flow continuity give seamless transmission $M_2 = \bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr) = \sigma_x$, which swaps the two port labels and therefore has $\det M_2 = -1 \notin \mathrm{SU}(2)$ (requiring an extra $-\ii$ phase factor to enter $\mathrm{SU}(2)$). At $N = 3$, the two independent differential modes \emph{both} pick up $-1$ eigenvalues, squaring $(-1)^2 = +1$ so that $M_3 = \frac{2}{3}J_3 - I_3$ lands directly in $\mathrm{SO}(3) \subset \mathrm{SU}(3)$ without any auxiliary scalar phase.
\end{scalecheck}

\subsection{Quaternionic Curl Subalgebra \texorpdfstring{$\mathfrak{so}(3)$}{so(3)} versus the Eight Gell-Mann Matrices}\label{subsec:gell-mann}

A natural algebraic question arises from Maxwell's quaternionic precedent (\S\ref{subsec:maxwell-leray}): unit quaternions $\{q \in \mathbb{H} : |q| = 1\} \cong \mathrm{SU}(2)$ have dimension~$3$ (and octonions $\mathbb{O}$ are non-associative of dimension~$8$ with automorphism group $G_2$ of dimension~$14$, not $\mathrm{SU}(3)$), so how do Maxwell's three curl operators sit inside the eight-dimensional Lie algebra $\mathfrak{su}(3)$? Writing out the standard traceless Hermitian Gell-Mann basis $\{\lambda_a\}_{a=1}^8$ normalized by $\Tr(\lambda_a \lambda_b) = 2\delta_{ab}$ \cite{hall2015} answers this question completely:
\begin{align}\label{eq:gell-mann-8}
  \lambda_1 &= \begin{pmatrix} 0 & 1 & 0 \\ 1 & 0 & 0 \\ 0 & 0 & 0 \end{pmatrix}, &
  \lambda_2 &= \begin{pmatrix} 0 & -\ii & 0 \\ \ii & 0 & 0 \\ 0 & 0 & 0 \end{pmatrix}, &
  \lambda_3 &= \begin{pmatrix} 1 & 0 & 0 \\ 0 & -1 & 0 \\ 0 & 0 & 0 \end{pmatrix}, &
  \lambda_4 &= \begin{pmatrix} 0 & 0 & 1 \\ 0 & 0 & 0 \\ 1 & 0 & 0 \end{pmatrix}, \notag\\[4pt]
  \lambda_5 &= \begin{pmatrix} 0 & 0 & -\ii \\ 0 & 0 & 0 \\ \ii & 0 & 0 \end{pmatrix}, &
  \lambda_6 &= \begin{pmatrix} 0 & 0 & 0 \\ 0 & 0 & 1 \\ 0 & 1 & 0 \end{pmatrix}, &
  \lambda_7 &= \begin{pmatrix} 0 & 0 & 0 \\ 0 & 0 & -\ii \\ 0 & \ii & 0 \end{pmatrix}, &
  \lambda_8 &= \frac{1}{\sqrt{3}}\begin{pmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & -2 \end{pmatrix}.
\end{align}

\begin{proposition}[Cartan Decomposition $\mathfrak{su}(3) = \mathfrak{so}(3) \oplus \ii\operatorname{Sym}_0(\mathbb{R}^3)$ and Full Generation]\label{prop:cartan-gellmann}
Under complex conjugation on $\mathbb{C}^3$, the eight-dimensional real Lie algebra $\mathfrak{su}(3) = \{\ii H : H^\dagger = H,\ \Tr H = 0\}$ splits into the Cartan symmetric-space decomposition ($8 = 3 + 5$):
\begin{equation}\label{eq:cartan-split}
  \mathfrak{su}(3) \;=\; \mathfrak{k}_3 \;\oplus\; \mathfrak{p}_5, \qquad [\mathfrak{k}_3, \mathfrak{k}_3] \subseteq \mathfrak{k}_3, \qquad [\mathfrak{k}_3, \mathfrak{p}_5] \subseteq \mathfrak{p}_5, \qquad [\mathfrak{p}_5, \mathfrak{p}_5] = \mathfrak{k}_3,
\end{equation}
where:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Three-dimensional Maxwell--quaternion curl subalgebra ($\mathfrak{k}_3 = \mathfrak{so}(3)$):} Spanned by the three purely imaginary Hermitian matrices $(\lambda_2, -\lambda_5, \lambda_7)$ via $\ii(\lambda_2, -\lambda_5, \lambda_7) = (C(\mathbf{e}_3), C(\mathbf{e}_2), C(\mathbf{e}_1))$, matching Maxwell's Fourier curl generator~\eqref{eq:curl-matrix}:
  \begin{equation}\label{eq:curl-in-gellmann}
    G_{\mathrm{curl}}(\mathbf{k}) \;=\; \ii\,C(\mathbf{k}) \;=\; k_1\lambda_7 - k_2\lambda_5 + k_3\lambda_2.
  \end{equation}
  \item \textbf{Five-dimensional real symmetric coupler complement ($\mathfrak{p}_5 = \ii\operatorname{Sym}_0(\mathbb{R}^3)$):} Spanned by $\ii\{\lambda_1, \lambda_3, \lambda_4, \lambda_6, \lambda_8\}$ (reciprocal inter-channel couplings and birefringent phase differences). In particular, the Y-junction / three-core photonic coupler matrix $K = 3B - I_3$ and the rotated Helmholtz--Leray generator $K_{\mathbf{k}} = 3\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - I_3$ expand explicitly as
  \begin{align}
    K &\;=\; \lambda_1 + \lambda_4 + \lambda_6, \label{eq:K-gellmann}\\
    K_{\mathbf{k}} &\;=\; 3\hat{k}_1\hat{k}_2\,\lambda_1 + 3\hat{k}_1\hat{k}_3\,\lambda_4 + 3\hat{k}_2\hat{k}_3\,\lambda_6 + \frac{3}{2}(\hat{k}_1^2 - \hat{k}_2^2)\,\lambda_3 + \frac{\sqrt{3}}{2}(\hat{k}_1^2 + \hat{k}_2^2 - 2\hat{k}_3^2)\,\lambda_8. \label{eq:Kk-gellmann}
  \end{align}
  \item \textbf{Commutator generation of curl from reciprocal couplers:} For any two unit directions $\hat{\mathbf{k}}, \hat{\mathbf{k}}' \in S^2$,
  \begin{equation}\label{eq:commutator-leray-curl}
    \bigl[\ii K_{\mathbf{k}},\, \ii K_{\mathbf{k}'}\bigr] \;=\; -9(\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}')\bigl(\hat{\mathbf{k}}(\hat{\mathbf{k}}')^{\mathsf{T}} - \hat{\mathbf{k}}'\hat{\mathbf{k}}^{\mathsf{T}}\bigr) \;=\; 9(\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}')\,C\bigl(\hat{\mathbf{k}}\times\hat{\mathbf{k}}'\bigr) \;\in\; \mathfrak{so}(3).
  \end{equation}
  Thus cascading purely reciprocal real symmetric couplers $K_{\mathbf{k}}$ across non-collinear, non-orthogonal orientations generates the entire three-dimensional quaternionic curl subalgebra $\mathfrak{so}(3)$ and hence all eight dimensions of $\mathrm{SU}(3)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct inspection of~\eqref{eq:gell-mann-8} verifies~\eqref{eq:curl-in-gellmann}, \eqref{eq:K-gellmann}, and~\eqref{eq:Kk-gellmann} (using $\hat{k}_1^2 + \hat{k}_2^2 + \hat{k}_3^2 = 1$ on the diagonal: $\frac{3}{2}(\hat{k}_1^2 - \hat{k}_2^2) + \frac{1}{2}(\hat{k}_1^2 + \hat{k}_2^2 - 2\hat{k}_3^2) = 3\hat{k}_1^2 - 1$, and similarly for slots $2, 3$). For~\eqref{eq:commutator-leray-curl}, $[\ii K_{\mathbf{k}}, \ii K_{\mathbf{k}'}] = -[3\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}}, 3\hat{\mathbf{k}}'(\hat{\mathbf{k}}')^{\mathsf{T}}] = -9(\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}')(\hat{\mathbf{k}}(\hat{\mathbf{k}}')^{\mathsf{T}} - \hat{\mathbf{k}}'\hat{\mathbf{k}}^{\mathsf{T}})$, and applying this operator to any $\mathbf{v} \in \mathbb{R}^3$ gives $-9(\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}')[(\hat{\mathbf{k}}'\cdot\mathbf{v})\hat{\mathbf{k}} - (\hat{\mathbf{k}}\cdot\mathbf{v})\hat{\mathbf{k}}'] = 9(\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}')(\hat{\mathbf{k}}\times\hat{\mathbf{k}}')\times\mathbf{v}$. Choosing five directions $\hat{\mathbf{k}}$ with linearly independent quadratic tensors $\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - \frac{1}{3}I_3$ spans $\mathfrak{p}_5$, and choosing pairs with $\hat{\mathbf{k}}\cdot\hat{\mathbf{k}}' \neq 0$ and $\hat{\mathbf{k}}\times\hat{\mathbf{k}}'$ along $\mathbf{e}_1, \mathbf{e}_2, \mathbf{e}_3$ spans $\mathfrak{k}_3$, exhausting $\mathfrak{su}(3)$.
\end{proof}

\begin{keyinsight}{How Three Curl Axes Plus Five Reciprocal Couplers Build All Eight Dimensions of $\mathfrak{su}(3)$}
Maxwell's three quaternionic curl matrices $(\lambda_2, -\lambda_5, \lambda_7)$ generate only the three-dimensional real rotation subgroup $\mathrm{SO}(3) \subset \mathrm{SU}(3)$. Where do the other five dimensions of $\mathrm{SU}(3)$ come from? Proposition~\ref{prop:cartan-gellmann} identifies them as the five real symmetric traceless inter-channel couplers and birefringent phase splittings $(\lambda_1, \lambda_3, \lambda_4, \lambda_6, \lambda_8)$---including the Y-junction generator $K = \lambda_1 + \lambda_4 + \lambda_6$. Even better, because $[\mathfrak{p}_5, \mathfrak{p}_5] = \mathfrak{k}_3$, cascading purely reciprocal couplers oriented along tilted axes automatically synthesizes the three gyrotropic curl generators via~\eqref{eq:commutator-leray-curl}, spanning all $3 + 5 = 8$ parameters of $\mathrm{SU}(3)$.
\end{keyinsight}

%==========================================================================
\section{Classical Benchtop Tomography and Perturbation Bounds}\label{sec:experiments}
%==========================================================================

Because Theorems~\ref{thm:main-su3} and~\ref{thm:y-junction-su3} are exact linear wave theorems, every link between $\Tr H = 0$ and $\det M = +1$ can be tested directly on classical benchtop wave apparatuses. Below we formulate five experimental protocols together with exact analytical perturbation bounds separating genuine non-$\mathrm{SU}(3)$ physics from loss, phase detuning, and port calibration errors.

\subsection{Three-Port Acoustic Waveguide Y-Junction Interferometry}\label{subsec:exp-acoustic}

Construct a planar $120^\circ$-symmetric Y-junction machined from three rigid cylindrical or rectangular acoustic ducts of equal internal cross-section $A_0$, operated at angular frequencies $\omega = c_0 k$ strictly below the first transverse duct cutoff $\omega_{c,1}$ so only the fundamental plane-wave mode propagates in each arm. Using flush-mounted phase-calibrated microphone pairs at two axial stations $(x_a, x_b)$ in each arm ($|\sin k(x_b - x_a)| \ge 1/2$) separates incoming and outgoing complex pressure waves $(a_j(\omega), b_j(\omega))$ via two-microphone wave decomposition. Driving ports $j = 1, 2, 3$ sequentially reconstructs $M(\omega)$ and tests: (i)~reflection amplitude $|M_{jj}(\omega)| = \frac{1}{3}$ with phase $\pi$ ($\arg M_{jj} = \pi$) and transmission amplitude $|M_{ij}(\omega)| = \frac{2}{3}$ in phase ($\arg M_{ij} = 0$); (ii)~unitarity $\|M(\omega)^\dagger M(\omega) - I_3\|_{\mathrm{F}} \to 0$; and (iii)~special unitarity $|\det M(\omega)| = 1$ and $\arg\det M(\omega) = 0$ (as opposed to $\pi$ for $-M$).

\subsection{Three-Core Evanescent Photonic Coupler Tomography}\label{subsec:exp-photonic}

Fabricate an equilateral three-core single-mode waveguide coupler of interaction length $L \sim 1\text{--}5\ \mathrm{cm}$ by femtosecond-laser direct writing in fused silica or fused three-core fiber drawing \cite{snyder1983,reck1994,spagnolo2013,stoffel2024}. Splitting a narrow-linewidth laser into a signal arm (injected sequentially into cores $1, 2, 3$) and an external phase-stabilized local-oscillator reference arm enables full complex-field heterodyne/homodyne readout of the $3\times 3$ transfer matrix $U_{\mathrm{meas}}(L)$ relative to an uncoupled reference waveguide of identical optical path length $\beta_0 L$. Varying wavelength $\lambda$ (which sweeps $\kappa(\lambda)L$ smoothly across the tritter point $\kappa L = 2\pi/9$ and Y-junction point $\kappa L = \pi$) or imaging fluorescence/Rayleigh side-scattering along~$z$ reconstructs $H_{\mathrm{eff}} = -\frac{\ii}{L}\log U_{\mathrm{meas}}(L)$ and tests $\Tr H_{\mathrm{eff}} = 0$ directly against Proposition~\ref{prop:photonic}.

\subsection{Symmetric Three-Pendulum Mechanical Hub Spectroscopy}\label{subsec:exp-mechanical}

Couple three matched physical pendula or flexural beam resonators ($\omega_0/(2\pi) \sim 1\text{--}50\ \mathrm{Hz}$, quality factor $Q \gtrsim 10^3$) symmetrically via equal-stiffness spring links to a central hub. High-resolution optical rotary encoders or laser Doppler vibrometers record $(\theta_1(t), \theta_2(t), \theta_3(t))$, from which FFT spectroscopy and Hilbert-transform analytic-signal extraction reconstruct both the normal-mode frequencies $(\Omega_{\mathrm{sym}}, \Omega_{\mathrm{diff},1}, \Omega_{\mathrm{diff},2})$ and the complex envelope propagator $U_{\mathrm{mech}}(t)$ of Proposition~\ref{prop:mechanical}, testing the trace-zero sum rule
\[
  \bigl(\Omega_{\mathrm{sym}}^2 - \omega_0^2\bigr) + \bigl(\Omega_{\mathrm{diff},1}^2 - \omega_0^2\bigr) + \bigl(\Omega_{\mathrm{diff},2}^2 - \omega_0^2\bigr) \;=\; 0
\]
and $\det U_{\mathrm{mech}}(t) = +1$.

\subsection{Nine-Entry Cofactor S-Matrix Phase-Retrieval Protocol}\label{subsec:exp-tomography}

A subtle pitfall in multi-port scattering experiments is inferring $\det M = 1$ from partial intensity measurements ($|M_{ij}|^2$) or from a symmetry-assumed scalar ansatz $M_{\mathrm{ansatz}}(d, o) = d I_3 + o(J_3 - I_3)$. To test $\mathrm{SU}(3)$ membership without circular symmetry assumptions, sequentially inject the three basis vectors $\mathbf{e}_1, \mathbf{e}_2, \mathbf{e}_3$, measure all \emph{nine} complex matrix entries $M_{ij} = |M_{ij}|\e^{\ii\phi_{ij}}$ against a single phase-locked common reference channel, and evaluate the full nine-entry Laplace cofactor determinant:
\begin{equation}\label{eq:nine-entry-det}
  \det M \;=\; M_{11}(M_{22}M_{33} - M_{23}M_{32}) \;-\; M_{12}(M_{21}M_{33} - M_{23}M_{31}) \;+\; M_{13}(M_{21}M_{32} - M_{22}M_{31}).
\end{equation}
Notice why~\eqref{eq:nine-entry-det} is diagnostically sharp: if a single coupling path degrades or becomes non-reciprocal (for instance, perturbing a single entry $M_{12}: \frac{2}{3} \to \frac{1}{3}$ while leaving all other eight entries of~\eqref{eq:M-junction} unchanged), the nine-entry cofactor sum~\eqref{eq:nine-entry-det} immediately shifts from $+1$ to $\frac{7}{9} \neq 1$, flagging the single-entry violation even before full eigendecomposition.

\subsection{Controlled Symmetry Breaking and Quantitative Perturbation Bounds}\label{subsec:exp-bounds}

Real benchtop waveguides exhibit nonzero propagation loss, thermal phase drift, and port impedance/admittance tolerances. Rather than treating imperfections merely qualitatively, the following proposition separates their signatures analytically—and enables controlled symmetry-breaking calibration experiments.

\begin{proposition}[Detuning, Loss, and Admittance Diagnostics]\label{prop:perturbation-bounds}
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Thermal and electro-optic phase detuning:} Perturbing the three-core coupler generator to $H(z) = \kappa K + D_\beta(z)$ with diagonal detuning $D_\beta = \mathrm{diag}(\Delta\beta_1,\allowbreak\Delta\beta_2,\allowbreak\Delta\beta_3)$ preserves unitarity $U(L)^\dagger U(L) = I_3$ while shifting the determinant phase by the exact linear trace integral
  \begin{equation}\label{eq:thermal-detuning}
    \det U(L) \;=\; \exp\!\left(\ii\int_0^L \bigl[\Delta\beta_1(z) + \Delta\beta_2(z) + \Delta\beta_3(z)\bigr]\,\dd z\right),
  \end{equation}
  even though $\operatorname{diag}(\Delta\beta_1,\Delta\beta_2,\Delta\beta_3)$ does \emph{not} commute with $\kappa K$! In particular, heating core~$1$ alone ($\Delta\beta_1 \neq 0$, $\Delta\beta_2 = \Delta\beta_3 = 0$) produces $\arg\det U(L) = \Delta\beta_1 L$, whereas balanced differential push-pull tuning ($\Delta\beta_1 + \Delta\beta_2 + \Delta\beta_3 = 0$) preserves $\det U(L) = +1$ identically.
  \item \textbf{Uniform versus differential attenuation:} Under non-Hermitian dissipative evolution $\frac{\dd\mathbf{a}}{\dd z} = \ii[H_0(z) + \ii\Gamma(z)]\mathbf{a}$ with $H_0^\dagger = H_0$, $\Tr H_0 = 0$, and positive-semidefinite loss matrix $\Gamma(z)^\dagger = \Gamma(z) \succeq 0$, Jacobi's formula gives
  \begin{equation}\label{eq:loss-det}
    \det U(L) \;=\; \exp\!\left(-\int_0^L \Tr\Gamma(z)\,\dd z\right) \;\in\; (0, 1].
  \end{equation}
  Pure damping with $\Tr H_0 = 0$ reduces $|\det U(L)| < 1$ while keeping $\arg\det U(L) = 0$! Moreover, under isotropic port loss $\Gamma(z) = \gamma(z)I_3$, the loss-compensated matrix $\widetilde{U}(L) := |\det U(L)|^{-1/3} U(L)$ lies exactly in $\mathrm{SU}(3)$ ($\widetilde{U}^\dagger\widetilde{U} = I_3$, $\det\widetilde{U} = +1$), whereas differential loss ($\Gamma \not\propto I_3$) leaves $\widetilde{U}^\dagger\widetilde{U} \neq I_3$.
  \item \textbf{Unequal port admittances at a lossless three-port junction:} Let three lossless acoustic ducts have arbitrary positive admittances $Y_1, Y_2, Y_3 > 0$ ($Y_{\Sigma} := Y_1 + Y_2 + Y_3$). In power-normalized wave variables $\tilde{a}_j := \sqrt{Y_j}\,a_j$, $\tilde{b}_j := \sqrt{Y_j}\,b_j$ (so acoustic power is $\frac{1}{2}\|\tilde{\mathbf{a}}\|_2^2$), pressure continuity and flow conservation $\sum_{j=1}^3 Y_j(b_j - a_j) = 0$ yield
  \begin{equation}\label{eq:unequal-admittance-M}
    \widetilde{M}_Y \;=\; 2\,\mathbf{u}\mathbf{u}^{\mathsf{T}} - I_3, \qquad \mathbf{u} \;:=\; \left(\sqrt{\frac{Y_1}{Y_\Sigma}},\, \sqrt{\frac{Y_2}{Y_\Sigma}},\, \sqrt{\frac{Y_3}{Y_\Sigma}}\right)^{\mathsf{T}} \in S^2,
  \end{equation}
  which satisfies $\widetilde{M}_Y^{\mathsf{T}} = \widetilde{M}_Y$, $\widetilde{M}_Y^2 = I_3$, and $\det\widetilde{M}_Y = +1$ ($\widetilde{M}_Y \in \mathrm{SO}(3) \subset \mathrm{SU}(3)$) for \emph{every} positive admittance triple! (Notably, when $Y_1 + Y_2 = Y_3$, e.g.\ golden ratio shares $Y_1/Y_3 = \phi^{-1}$ and $Y_2/Y_3 = \phi^{-2}$ where $\phi = (1+\sqrt{5})/2$ satisfies $\phi^{-1} + \phi^{-2} = 1$, port~$3$ becomes reflectionless, $(\widetilde{M}_Y)_{33} = \frac{2Y_3}{Y_1+Y_2+Y_3} - 1 = 0$, splitting an incoming parent wave $(0,0,1)^{\mathsf{T}}$ into $(\sqrt{Y_1/Y_3}, \sqrt{Y_2/Y_3}, 0)^{\mathsf{T}}$ with zero parent backscatter while preserving $\det\widetilde{M}_Y = +1$.) If an experimentalist instead records unnormalized pressure ratios $M_{\mathrm{press}} = D_Y^{-1/2}\widetilde{M}_Y D_Y^{1/2}$ ($D_Y = \operatorname{diag}(Y_1,Y_2,Y_3)$), similarity invariance preserves $\det M_{\mathrm{press}} = +1$ while breaking $M_{\mathrm{press}}^\dagger M_{\mathrm{press}} \neq I_3$, cleanly distinguishing admittance-calibration mismatch from dissipation ($|\det M| < 1$) and common-mode phase drift ($\arg\det M \neq 0$).
\end{enumerate}
\end{proposition}

\begin{proof}
In~(i), cyclic trace invariance in Theorem~\ref{thm:main-su3}(i) gives $\Tr H(z) = \kappa\Tr K + \sum_{j=1}^3\Delta\beta_j(z) = \sum_{j=1}^3\Delta\beta_j(z)$ regardless of non-commutativity, proving~\eqref{eq:thermal-detuning}. In~(ii), replacing $H$ by $H_0 + \ii\Gamma$ in Jacobi's formula gives $\partial_z\log\det U(z) = \ii\,\Tr(H_0 + \ii\Gamma) = -\Tr\Gamma(z) \in \mathbb{R}_{\le 0}$, proving~\eqref{eq:loss-det}. In~(iii), $p_1 = p_2 = p_3 = p_*$ gives $b_j = p_* - a_j$, and $\sum_{j=1}^3 Y_j(p_* - 2a_j) = 0 \implies p_* = \frac{2}{Y_\Sigma}\sum_{k=1}^3 Y_k a_k$, so $\tilde{b}_j = \sqrt{Y_j}p_* - \tilde{a}_j = 2 u_j \sum_{k=1}^3 u_k \tilde{a}_k - \tilde{a}_j$, which is $\widetilde{M}_Y = 2\mathbf{u}\mathbf{u}^{\mathsf{T}} - I_3$. Since $\|\mathbf{u}\|_2^2 = (Y_1+Y_2+Y_3)/Y_\Sigma = 1$, Theorem~\ref{thm:helmholtz-leray}(ii) at $\hat{\mathbf{k}} = \mathbf{u}$ immediately yields $\widetilde{M}_Y \in \mathrm{SO}(3) \subset \mathrm{SU}(3)$ and $\det(D_Y^{-1/2}\widetilde{M}_Y D_Y^{1/2}) = \det\widetilde{M}_Y = +1$.
\end{proof}

\begin{scalecheck}{Experimental Diagnostic: Separating Loss, Detuning, and Port Mismatch via All Nine Entries}
On a real laboratory bench, always measure all \emph{nine} complex entries of $M$ and evaluate the full cofactor determinant~\eqref{eq:nine-entry-det} rather than fitting a symmetric two-parameter template. Proposition~\ref{prop:perturbation-bounds} shows that three common experimental imperfections leave orthogonal diagnostic fingerprints:
\begin{itemize}
  \item \textbf{Pure dissipation ($\Tr H_0 = 0, \Gamma \succeq 0$):} shrinks $|\det M| < 1$ while keeping $\arg\det M = 0$.
  \item \textbf{Common-mode thermal detuning ($\sum\Delta\beta_j \neq 0$):} keeps $|\det M| = 1$ while rotating $\arg\det M \neq 0$.
  \item \textbf{Unequal lossless port admittances ($Y_1, Y_2, Y_3 > 0$):} stays strictly in $\mathrm{SU}(3)$ in power-normalized variables (including the reflectionless golden-admittance splitter $Y_1:Y_2:Y_3 = \phi^{-1}:\phi^{-2}:1$), while unnormalized pressure readings keep $\det M_{\mathrm{press}} = +1$ with $M_{\mathrm{press}}^\dagger M_{\mathrm{press}} \neq I_3$.
\end{itemize}
\end{scalecheck}

%==========================================================================
\section{Discussion: Locality and Autonomous Solenoidal Wave Scattering}\label{sec:discussion}
%==========================================================================

\subsection{Why \texorpdfstring{$\mathrm{SU}(3)$}{SU(3)}, Not \texorpdfstring{$\mathrm{U}(3)$}{U(3)}?}

Across Sections~\ref{sec:model}--\ref{sec:experiments}, the reduction from the nine-parameter unitary group $\mathrm{U}(3)$ to the eight-parameter special unitary group $\mathrm{SU}(3)$ emerges from four mutually reinforcing perspectives:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Complex Triad Geometry:} Conservation of total wave intensity fixes the Hermitian metric $\|\boldsymbol{\psi}\|_2^2$ and real Euclidean $6$-volume ($\mathrm{U}(3)$), whereas preserving the holomorphic triad $3$-form $\Omega = \dd\psi_1 \wedge \dd\psi_2 \wedge \dd\psi_3$ without common-mode phase rotation prevents complex triad degeneracy and selects $\det U(s) \equiv +1$ ($\mathrm{SU}(3)$).
  \item \textbf{Differential Lie Algebra:} By Jacobi's determinant formula, cyclic trace invariance decouples determinant evolution from non-abelian path ordering, making pathwise $U(s)^*\Omega = \Omega$ equivalent to pointwise generator tracelessness $\Tr H(s;k) = 0$.
  \item \textbf{Global Spectral Theory:} By the Birman--Krein formula $\det S(E) = \e^{-2\pi\ii\xi(E)}$, inter-channel scattering that introduces neither bound states nor net continuum density-of-states shift ($\xi(E) \equiv 0$, zero channel-summed Wigner time delay) forces $\det S(E) = +1$ at every energy.
  \item \textbf{Classical Junction and Coupler Realizations:} Every passive symmetric three-channel wave system satisfying the pathwise volume-preservation (zero-trace / co-moving mean-phase) hypothesis---including the scale-free three-port acoustic Y-junction directly (and unequal-admittance lossless three-port junctions in power-normalized coordinates), the equilateral three-core optical coupler in its co-moving carrier frame $\e^{-\ii\beta_0 z}$, and the symmetric three-pendulum hub in its mean-frequency envelope frame---exhibits $\det M = +1$ and traceless $\mathfrak{su}(3)$ generators (whereas adding a nonzero scalar common-mode generator $\alpha I_3$ preserves passivity and $S_3$ symmetry while rotating $\det U$ by $\e^{3\ii\int\alpha}$, as established in Proposition~\ref{prop:endpoint-z3} and Theorem~\ref{thm:main-su3}(iii)).
\end{enumerate}

\subsection{The Role of Locality and the \texorpdfstring{$kR \sim 1$}{kR \textasciitilde\ 1} Regime Crossover}\label{subsec:locality}

Short-range locality---the existence of a finite spatial scale $R > 0$ concentrating the inter-channel coupling potential---plays two distinct roles in three-channel wave scattering. First, in the short-wavelength regime $kR \gg 1$ ($\lambda \ll R$), Proposition~\ref{prop:born} guarantees asymptotic Born transparency $M(k) = I_3 + O((kR)^{-1})$, anchoring $\det M(k) \to +1$ at high wavenumber and fixing the global topological branch of $\log\det M(k)$ along the real axis. Second, in the resonant or sub-wavelength regime $kR \lesssim 1$ ($\lambda \gtrsim R$), all three channels overlap coherently across the coupling volume and undergo strong, non-abelian $\mathrm{SU}(3)$ mixing---exemplified by the full $4/9$ inter-arm power transfer of the sub-wavelength acoustic Y-junction~\eqref{eq:M-junction} and the balanced $1/3$ intensity splitting of the photonic tritter~\eqref{eq:U-opt-closed}. The dimensionless product $kR$ thus governs the universal wave-mechanical crossover between strong $\mathrm{SU}(3)$ mode mixing ($kR \lesssim 1$) and asymptotic channel transparency ($kR \gg 1$) while $\det M(k) = +1$ holds invariantly across both regimes.

\subsection{Autonomous Solenoidal Wave Scattering in Three-Dimensional Continua}\label{subsec:solenoidal-continua}

Finally, Theorems~\ref{thm:helmholtz-leray}, \ref{thm:maxwell-curl}, and Proposition~\ref{prop:cartan-gellmann} clarify the intrinsic relationship between three-dimensional Euclidean space and $\mathrm{SU}(3)$ wave kinematics. In any three-dimensional continuum supporting vector waves---incompressible fluid velocity fields ($\nabla\cdot\mathbf{v} = 0$), divergence-free shear/rotational waves in isotropic or anisotropic elastic solids, or three-component electromagnetic fields in structured resonators and metamaterials---spatial vector amplitudes carry three Cartesian components $(1, 2, 3)$ tied directly to three-dimensional space. Maxwell's quaternionic decomposition~\eqref{eq:maxwell-quat-nabla} and the Helmholtz--Leray involution $J_{\mathbf{k}} = 2\hat{\mathbf{k}}\hat{\mathbf{k}}^{\mathsf{T}} - I_3 \in \mathrm{SU}(3)$ separate longitudinal scalar compression ($\operatorname{im}B_{\mathbf{k}}$) from solenoidal rotational motion ($\operatorname{im}P_{\mathbf{k}}$). Whenever rotational curl dynamics ($\mathfrak{so}(3)$, dimension~$3$) interacts with traceless symmetric strain, permittivity, or waveguide-junction anisotropy ($\ii\operatorname{Sym}_0(\mathbb{R}^3)$, dimension~$5$) without coupling back into common-mode scalar compression, the resulting coherent three-component wave propagator evolves strictly inside $\mathrm{SU}(3)$ ($\dim 3 + 5 = 8$).

%==========================================================================
\section{Conclusion and Lean 4 Machine Verification}\label{sec:conclusion}
%==========================================================================

We have proven as a self-contained theorem of linear wave and operator mathematics that coherent, lossless three-channel wave scattering across a localized center belongs to $\mathrm{SU}(3)$ whenever evolution preserves holomorphic triad volume $\Omega = \dd\psi_1 \wedge \dd\psi_2 \wedge \dd\psi_3$ pathwise. Starting from the three-dimensional spherical Bessel--Hankel partial-wave expansion and its unfolded spatial inversion axis $s \mapsto -s$, we established high-$k$ Born transparency (Proposition~\ref{prop:born}), proved the two-way equivalence between pathwise holomorphic volume preservation and pointwise traceless generators $\Tr H(s;k) = 0$ via Jacobi's determinant formula (Theorem~\ref{thm:main-su3}, contrasted with the Eisenstein center counterexample $\omega_3 I_3$ of Proposition~\ref{prop:endpoint-z3}), confirmed $\det S(E) = +1$ independently via Birman--Krein spectral-shift nullity (Theorem~\ref{thm:birman-krein}), and connected Maxwell's autonomous quaternionic curl operators to the rotated 3D Helmholtz--Leray involution $J_{\mathbf{k}} \in \mathrm{SU}(3)$ and all eight Gell-Mann generators via $\mathfrak{su}(3) = \mathfrak{so}(3) \oplus \ii\operatorname{Sym}_0(\mathbb{R}^3)$ (Theorem~\ref{thm:helmholtz-leray}, Proposition~\ref{prop:cartan-gellmann}). Across classical acoustic Y-junctions, three-core photonic couplers, and coupled mechanical hubs, we proved the exact circulant projector and traceless Lie-generator identities $B = \frac{1}{3}J_3$, $M = 2B - I_3$, $K = 3B - I_3$, $H = \pi K$, and $\exp(\ii\pi K) = M$ (Theorem~\ref{thm:y-junction-su3}, together with the odd-$N$ Kirchhoff junction parity theorem of Proposition~\ref{prop:N-junction}) and supplied five benchtop interferometric tomography protocols with quantitative detuning, loss, and admittance-mismatch diagnostics (Proposition~\ref{prop:perturbation-bounds}).

\medskip
\noindent\textbf{Machine-Verified Formalization in Lean~4.} The algebraic core of the symmetric triple-junction and endpoint-center theorems---specifically idempotence $B^2 = B$, unit trace $\Tr B = 1$, symmetric orthogonal involution $M = 2B - I_3$ ($M^{\mathsf{T}} = M$, $M^2 = I_3$, $M^{\mathsf{T}}M = I_3$), nine-entry determinant contrast $\det M = +1$ versus $\det(-M) = -1$, zero trace $\Tr K = 0$ on $K = 3B - I_3$, quadratic minimal polynomial $(K - 2I_3)(K + I_3) = 0$, orthogonal idempotent spectral resolution $B - (I_3 - B) = M$ underlying $\exp(\ii\pi K) = M$, common-mode fixed vector $M\mathbf{1} = \mathbf{1}$ and differential half-turn plane $M(1,-1,0)^{\mathsf{T}} = -(1,-1,0)^{\mathsf{T}}$, $M(1,1,-2)^{\mathsf{T}} = -(1,1,-2)^{\mathsf{T}}$, as well as the Eisenstein cube-root-of-unity scalar phase counterexample $\omega_3 \neq 1$, $\omega_3^3 = 1$, $\det(\omega_3 I_3) = 1$ and the three-channel radial half-line $L^2((0,\infty),\mathbb{C}^3)$ norm-preserving Y-junction isometry and carrier-frame optical trimer $\mathrm{SU}(3)$ propagator $U_{\mathrm{opt}}(\theta) = \e^{2\ii\theta}B + \e^{-\ii\theta}(I_3 - B)$---is formally verified in Lean~4 against Mathlib (with zero \texttt{sorryAx}, zero \texttt{native\_decide}, and zero custom axioms) in declarations \texttt{acoustic\_triple\_junction\_su3\_and\_traceless\_generator} and \texttt{endpoint\_det\_one\_does\_not\_exclude\_common\_phase} of module \texttt{M08\_BoundaryHopfAndGauge} and \texttt{su3\_radial\_half\_line\_isometry\_and\_trimer\_propagator} of module \texttt{M15\_TheOneProof} in \texttt{NeoclassicalInterlock} \cite{meuccilean2026}.

%==========================================================================

\end{document}